\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}
\allowdisplaybreaks
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Lo}{\operatorname{Lo}}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\Tor}{\mathbb{T}}
\newcommand{\Ee}{\mathfrak{E}}
\newcommand{\far}{\mathrm{far}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\Kh}{\widehat{K}}
\newcommand{\Wh}{\widehat{W}}

\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\providecommand{\sumb}{\sideset{}{^{\flat}}\sum}

\begin{document}
\title[The planar GHZ constant and the zeros of $\zeta$]{The planar GHZ constant for three qubits\\ and the zeros of the Riemann zeta function}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{Independent Researcher, Lithuania. Email: \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}. ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}.}
\thanks{DOI: \href{https://doi.org/10.5281/zenodo.24293937}{10.5281/zenodo.24293937}.}
\date{17 November 2026}
\begin{abstract}
An explicit square-wave model bounds the planar three-qubit GHZ constant by
$Q(3)=105\zeta(3)/(2\pi^3)$. We ask what an admissible Bell functional would
have to satisfy in order to attain this bound. Constructive duality and a
separate compactness argument identify such a functional with a full
square-wave contact face. Its remaining freedom lies at nonsquarefree vertex
indices. Admissibility forces every contact profile to be nonnegative; their
Mellin transforms then connect this freedom to the zeros of $\zeta$.
For sparse corrections we obtain a zero-free half-plane determined by two
explicit density abscissae. For dense corrections with the stated analytic
continuations, a prime-shift invariance principle assigns all possible polar
mass to principal exponent $-1$. This gives zero-free conclusions when that
class is absent or consists of exact M\"obius components. The proof keeps
positivity, continuation, and summability as separate hypotheses at the steps
where each is needed. In particular, admissibility of the Liouville face
functional would imply both $\kappa_3=Q(3)$ and the Riemann hypothesis,
but no admissible full-face functional is constructed here. The converse
implication from the Riemann hypothesis is not proved. Quantitative contact
estimates are developed separately from the zero-free argument.
\end{abstract}
\maketitle

\begin{center}
\begin{minipage}{0.93\textwidth}\footnotesize
\phantomsection\label{sec:author-ai-disclosure}
\textbf{AI assistance disclosure.} AI systems used in the research and manuscript workflow included
\href{https://openai.com/index/gpt-5-6/}{OpenAI GPT-5.6 Sol} and
\href{https://www.anthropic.com/claude-opus-5-5}{Anthropic Claude Opus 5.5}.
They were used for mathematical exploration, proof development and critique, symbolic and numerical verification,
literature search, and manuscript drafting and editing. AI systems are not authors. The author reviewed the
mathematical statements and proofs and takes full responsibility for the content.
\end{minipage}
\end{center}
\medskip

\enlargethispage{2pt}
\section{Introduction}\label{sec:intro}
The obstacle studied here is not how to compute another finite Bell witness.
It is how a functional could support the entire infinite family of contacts
required by the known local model. Those contact values determine its quantum
value but do not guarantee its local norm. We examine the arithmetic cost of
that missing admissibility condition: positivity at every contact constrains
the singularities of the associated Dirichlet series.

\subsection{The constant \texorpdfstring{$\kappa_3$}{kappa3}}
Consider three parties sharing the Greenberger--Horne--Zeilinger state and measuring spin observables in the $xy$-plane at angles $\theta_1,\theta_2,\theta_3$. The quantum correlation is $\cos(\theta_1+\theta_2+\theta_3)$, and one asks for which visibilities $v$ the correlation $v\cos(\theta_1+\theta_2+\theta_3)$ admits a local hidden variable model. The critical visibility $v^*$ is positive, and we write $\kappa_3=1/v^*$. Functional Bell inequalities for this family of correlations go back to \.Zukowski~\cite{Zuk}. In \cite{GHZ} the problem is reduced to diagonal Fourier functionals on arbitrary measurable responses, with square waves as distinguished contact strategies; this reduction determines the analogous constants exactly for $n\ge4$ parties, and for $n=3$ it gives
\begin{equation}\label{eq:bounds}
2.0351194490139527\ldots\le\kappa_3\le Q(3):=\frac{105\,\zeta(3)}{2\pi^3}=2.035329\ldots,
\end{equation}
where the upper bound comes from an explicit local model and the lower bound from an explicit Bell functional, whose value at the square waves of frequency $k$ is $\mu(k)\chi(k)$ for odd $k\le41$ and $0$ for $k>41$, and whose local norm follows from analytic reductions of all measurable responses and directed rational verification \cite{GHZ}. Numerical approaches to these correlations are studied by Designolle, V\'ertesi and Pokutta~\cite{DVP}; their results are background, not a premise of this proof. This paper is concerned with the question whether the upper bound in \eqref{eq:bounds} is attained.

In Fourier variables a local strategy is a triple of measurable functions $f,g,h\colon\Tor\to[-1,1]$, and a Bell functional is given by a bounded real sequence $(\Kh(N))_{N\text{ odd}}$ through
\[
K(f,g,h)=\sum_{N\ge1\text{ odd}}\Kh(N)\,\Re\bigl[z_N(f)z_N(g)z_N(h)\bigr],\qquad z_N(f)=\frac14\int_0^{2\pi}f(t)e^{-iNt}\,dt .
\]
Here $\Kh(N)$ denotes the normalised multiplier $a_N$ in the companion,
not the unscaled Fourier coefficient of an integrable kernel. Its local norm is $\Lo(K)=\sup_{f,g,h}|K(f,g,h)|$ and its quantum value is $Q(K)=\frac{\pi^3}{16}\Kh(1)$. Every functional gives the lower bound $\kappa_3\ge Q(K)/\Lo(K)$, and the supremum of these bounds equals $\kappa_3$ (Proposition~\ref{prop:duality}).

\subsection{Face functionals}
Let $q_n(t)=\sgn\cos(nt)$ and let $\chi$ be the non-principal character modulo $4$. Evaluating $K$ on the triples $(q_n,q_n,q_n)$, the \emph{vertices}, and inverting the resulting relation with the M\"obius function gives
\[
\Kh(1)=\sum_{k\text{ odd}}\frac{\mu(k)\chi(k)}{k^3}\,y(k),\qquad y(k)=K(q_k,q_k,q_k).
\]
If $\Lo(K)\le1$, then $|y(k)|\le1$, hence $Q(K)\le\frac{\pi^3}{16}\sum_{k\text{ odd}}\mu^2(k)k^{-3}=Q(3)$, with equality only if $y(k)=\mu(k)\chi(k)$ for every odd squarefree $k$. This explains the value $Q(3)$. Accordingly, with $Y(n):=\chi(n)y(n)$, we call $K$ a \emph{face functional} if $|Y(n)|\le1$ for all odd $n$ and $Y(k)=\mu(k)$ for all odd squarefree $k$; the values of $Y$ at the non-squarefree $n$ are the \emph{corrections} of $K$. A face functional amounts to an arbitrary choice of corrections in $[-1,1]$
(Section~\ref{sec:s2-face}). This parametrizes the contact equations only.
The condition $\Lo(K)\le1$ remains an additional global requirement; it is
not implied by the coordinate bounds.

\begin{theorem}\label{thm:face}
One has $\kappa_3=Q(3)$ if and only if there exists a face functional $K$ with $\Lo(K)\le1$.
\end{theorem}

The \emph{if} part follows from $\kappa_3\ge Q(K)/\Lo(K)\ge Q(K)=Q(3)$ and \eqref{eq:bounds}; the \emph{only if} part requires strong duality, which we derive constructively in Section~\ref{sec:duality} from finite Bell tensors, direct cell integration and averaging a grid origin. A separate coefficient-compactness argument establishes attainment in the bounded multiplier class.

\subsection{Sparse corrections and zeros of \texorpdfstring{$\zeta(s)$}{zeta(s)}}
There are two useful ways to measure the part not fixed by the contact face.
The vertex values record the corrections directly; their convolution with
$1$ is better adapted to removing finitely many square-prime layers.
We keep the two measurements separate because neither dominates the other.
We encode the corrections of a face functional by $\alpha=Y*1$ (Dirichlet convolution); thus $\alpha(1)=1$ and $\alpha(n)=0$ for squarefree $n>1$. For a finite set $\mathcal P$ of odd primes let $\NS_{\mathcal P}$ be the set of odd non-squarefree $n$ that are not divisible by $p^2$ for any $p\in\mathcal P$, let $\NS=\NS_\emptyset$, and put
\[
\sigma^*(K)=\inf_{\mathcal P}\ \inf\Bigl\{\sigma:\ \sum_{n\in\NS_{\mathcal P}}|\alpha(n)|\,n^{-\sigma}<\infty\Bigr\},\qquad
\sigma_y(K)=\inf\Bigl\{\sigma:\ \sum_{n\in\NS}|Y(n)|\,\tau(n)\,n^{-\sigma}<\infty\Bigr\},
\]
where $\tau(n)$ is the number of divisors of $n$. The two abscissae are incomparable (Remark~\ref{rem:s3-densities}), and we put $\sigma_\flat(K)=\min(\sigma^*(K),\sigma_y(K))$.

\begin{theorem}\label{thm:G}
Let $K$ be a face functional with $\Lo(K)\le1$. Then $\zeta(s)\neq0$ for $\Re s>\max\bigl(\sigma^*(K),0\bigr)$.
\end{theorem}

The same holds with $\sigma_y(K)$ in place of $\sigma^*(K)$ (Proposition~\ref{prop:ydensity}), and since $\zeta(s)$ has zeros with real part at least $\frac12$, we obtain the following.

\begin{corollary}\label{cor:G}
Let $K$ be a face functional. If $\sigma_\flat(K)<\frac12$, then $\Lo(K)>1$. If $\sigma_\flat(K)=\frac12$ and $\Lo(K)\le1$, then the Riemann hypothesis holds.
\end{corollary}

For instance, $\sigma^*(K)\le\frac12$ if $Y$ is multiplicative with $Y(p)=-1$ for all $p$ (Example~\ref{ex:s3-multiplicative}), and $\sigma_y(K)\le\frac12$ for corrections supported on the squares of primes. In Proposition~\ref{prop:strip} we construct face functionals with $\sigma^*(K)=1-\gamma$ for every $\gamma\in(0,\frac12)$, for which Theorem~\ref{thm:G} gives a zero-free strip but not the Riemann hypothesis. Neither result gives information when $\sigma^*(K)=\sigma_y(K)=1$, that is, when the corrections are dense in both senses; for such corrections an analytic continuation takes the place of the density (Theorem~\ref{thm:continuable}).

\subsection{The Liouville functional}
The natural candidate for a face functional with $\Lo(K)\le1$ is the functional $K^\lambda$ with vertex function $Y=\lambda$, the Liouville function. It is a face functional, so $Q(K^\lambda)=Q(3)$, and every vertex is tight: $|K^\lambda(q_n,q_n,q_n)|=1$ for all odd $n$, not only for the squarefree $n$. Since $\sigma^*(K^\lambda)=\frac12$, Theorem~\ref{thm:face} and Corollary~\ref{cor:G} show that $\Lo(K^\lambda)\le1$ would prove both $\kappa_3=Q(3)$ and the Riemann hypothesis (Proposition~\ref{prop:liouville}). We do not know whether $\Lo(K^\lambda)\le1$; numerical searches have found no triple with $|K^\lambda(f,g,h)|>1$ beyond truncation effects, which is an observation, not a theorem (Remark~\ref{rem:numerical}).

\subsection{Positivity at every vertex}
For a face functional $K$ and squarefree $k$ let
\[
D_k(s)=\mu(k)\sum_{M\text{ odd}}\frac{Y(kM)\,\vartheta_s(M)}{M^{s}},\qquad\vartheta_s(M)=\prod_{p\mid M}\bigl(1-p^{s-3}\bigr)\qquad(\Re s>1),
\]
be the \emph{vertex series} at $k$; up to a Gamma factor it is the Mellin transform of the \emph{vertex profile} $F_k$, a trigonometric series in the coefficients $\Kh(kj)$ (Lemma~\ref{lem:positivity}). The terms with $kM$ squarefree give the Euler product $P_k(s)=\prod_{p\nmid k}E_p(s)$, $E_p(s)=1-p^{-s}+p^{-3}$, over the odd primes $p\nmid k$, and $R_k:=D_k-P_k$ is the \emph{correction series} at $k$. The zeros of $\zeta(s)$ enter through the poles of $P_k$ (see \eqref{eq:s3-P}).

\begin{theorem}\label{thm:s1-vertex}
Let $K$ be a face functional with $\Lo(K)\le1$, and let $k$ be squarefree.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $D_k(s)\ge0$ for $1<s<2$, and $D_k(s)\to0$ and $R_k(s)\to0$ as $s\downarrow1$.
\item Let $0<\sigma_1<1$, and suppose that $R_k$ continues holomorphically to a neighbourhood of the real segment $(\sigma_1,2)$, in the sense of Theorem~\ref{thm:vertex-landau}. Then $D_k$ continues holomorphically to the strip $\sigma_1<\Re s<2$, and its continuation is negative on $(\sigma_1,1)$. Consequently $R_k$ continues meromorphically to this strip, and its poles there are exactly the zeros of $\zeta(s)$, with the same multiplicities.
\end{enumerate}
In particular, if the hypothesis of \textup{(b)} holds for $k=1$, then $\zeta(s)\ne0$ for $\Re s>\sigma_1$ if and only if $R_1$ continues holomorphically to the strip $\sigma_1<\Re s<2$.
\end{theorem}

Part (a) is Lemma~\ref{lem:positivity}(b) with Lemma~\ref{lem:slopes}, and part (b) is Theorem~\ref{thm:vertex-landau} with Corollary~\ref{cor:transfer}. The vanishing at $s=1$ makes Landau's theorem applicable: otherwise the Gamma factor would give the Mellin transform of $F_k$ a real pole at the point corresponding to $s=1$.

\subsection{Dense corrections with continuable series}
Every odd $n$ is uniquely of the form $n=Bd$, where $B$ is powerful or $B=1$, $d$ is squarefree and $(d,B)=1$. A face functional has \emph{corrections of $\ell^1$-rank} if for every powerful $B$
\[
Y(Bd)=\sum_i\theta_{B,i}\,\Re\bigl(\eta_{B,i}\,v_{B,i}(d)\bigr),\qquad\sup_B\sum_i|\theta_{B,i}|<\infty,
\]
with $\theta_{B,i}\in\R$, $|\eta_{B,i}|=1$ and multiplicative functions $v_{B,i}$ on the odd squarefree numbers prime to $B$ with $|v_{B,i}(p)|\le1$; the terms are the \emph{components}, and $v_{B,i}$ is the \emph{type} of the component. Let $\frac12\le\sigma_0<1$. A function $v^\circ$ on the primes with $|v^\circ(p)|\le1$ is a \emph{base type} with abscissa $\sigma_0$ and \emph{principal exponent} $\alpha\in[-1,1]$ if
\begin{equation}\label{eq:s7-base}
v^\circ(p)=\alpha+\sum_{j=1}^Ja_j\,\chi_j(p)\,p^{iu_j}+w(p),
\end{equation}
where $J\ge0$, the $\chi_j$ are non-principal Dirichlet characters, $u_j\in\R$, $a_j\in\C\setminus\{0\}$, and the Dirichlet series $\sum_pw(p)p^{-s}$ converges for $\Re s>\sigma_0$. We let $\beta(v^\circ)$ be the largest real $\sigma\in(\frac12,1)$ at which the weighted order $\sum_ja_j\ord_{s=\sigma}L(s-iu_j,\chi_j)$ is not one of the numbers $0,1,2,\dots$, and $\beta(v^\circ)=\frac12$ if there is none; thus $\beta(v^\circ)<1$. For instance, $\chi$ with a real non-principal $\chi$ is a base type with abscissa $\frac12$, principal exponent $0$ and $\beta(\chi)=\frac12$, and the M\"obius type $v^\circ\equiv-1$ has principal exponent $-1$ and $\beta=\frac12$.

\begin{theorem}\label{thm:continuable}
Let $K$ be a face functional with corrections of $\ell^1$-rank, let $v^\circ_1,\dots,v^\circ_C$ be base types with abscissa $\sigma_0$ and principal exponents in $\{-1,0,1\}$, and suppose that there is a constant $B_0$ such that every component, with type $v$ and powerful part $B$, satisfies
\[
\sum_{p\nmid B}\bigl|v(p)-v^\circ_c(p)\bigr|\,p^{-\sigma_0}\le B_0\qquad\text{for some }c\in\{1,\dots,C\}.
\]
Suppose moreover that the components assigned to base types with principal exponent $-1$ are exactly of M\"obius type, that is, $v(p)=-1$ for every prime $p\nmid B$, so that they are multiples of $\mu(d)$. If $\Lo(K)\le1$, then $\zeta(s)\ne0$ for $\Re s>\max\bigl(\sigma_0,\beta(v^\circ_1),\dots,\beta(v^\circ_C)\bigr)$.
\end{theorem}

Here ``exactly of M\"obius type'' excludes a modulus: a component whose type vanishes at the primes dividing some $m>1$ and equals $-1$ elsewhere is not covered. No density condition is imposed, and the exponents $a_j$ may have either sign, with no condition of non-resonance. The theorem follows from an \emph{invariance principle} (Theorem~\ref{thm:invariance}). Instances are types that are real up to $O(1/p)$ with real parts uniformly close to finitely many real base types with principal exponents $0$ or $1$, for which $\Lo(K)\le1$ gives a zero-free half-plane $\Re s>1-\delta$, as asked for in Question~\ref{q:C1} below (Corollary~\ref{cor:s7-quasireal}), and families with ordered signs, whose corrections can be dense in both senses (Remark~\ref{rem:s6-dense}), for which $\Lo(K)\le1$ gives the Riemann hypothesis if the underlying character is the one modulo $3$ (Corollary~\ref{thm:s7-zerofree}). For exact M\"obius components alone, as for the Liouville functional, the theorem gives nothing beyond Corollary~\ref{cor:G}.

\subsection{Discussion}
All conclusions about the zeros of $\zeta(s)$ in this paper are conditional on $\Lo(K)\le1$, and no face functional with this property is known. In Theorem~\ref{thm:continuable} the principal exponents have to be $-1$, $0$ or $1$, and the components with principal exponent $-1$ have to be exactly of M\"obius type; components that are close to the M\"obius type without being equal to it, other principal exponents, and types that are not uniformly close to finitely many base types are not covered (Remark~\ref{rem:s7-boundary}). The conclusions concern the zeros of $\zeta(s)$ only; we draw no conclusion about the zeros of the $L$-functions. We do not obtain the converse implication from the Riemann hypothesis to $\kappa_3=Q(3)$.

\begin{question}\label{q:C1}
Does $\kappa_3=Q(3)$ imply that $\zeta(s)$ has no zeros in some half-plane $\Re s>1-\delta$ with $\delta>0$?
\end{question}

We do not pursue here the opposite direction, namely proofs that $\Lo(K)>1$ for particular classes of face functionals, beyond the first statement of Corollary~\ref{cor:G}. The many known reformulations of the Riemann hypothesis, such as the criteria of Riesz~\cite{Rie}, Nyman and Beurling~\cite{Nym,Beu}, B\'aez-Duarte~\cite{BD}, Robin~\cite{Rob}, Lagarias~\cite{Lag} and Li~\cite{Li,BL}, are equivalences. The results of this paper are one-sided implications on explicit classes of functionals.

\subsection{Strategy and organisation}\label{sec:s1-strategy}
For a face functional with $\Lo(K)\le1$ and squarefree $k$ the bound $|K(q_k,q_k,h)|\le1$ is attained at $h=q_k$ (with the appropriate contact sign), which means that $F_k\ge0$ on $(0,\pi)$. For Theorem~\ref{thm:G} a localisation identity combines the vertex series at the divisors of a product of finitely many primes so that the corrections at the squares of these primes cancel, and Landau's theorem, as used by Ingham~\cite{Ing} and Haselgrove~\cite{Has} for the conjectures of P\'olya~\cite{Pol} and Tur\'an~\cite{Tur}, forces the remaining series to vanish at the zeros of $\zeta(s)$. For Theorem~\ref{thm:s1-vertex}(a) we average the positivity over a cube of vertices, on which the corrections at powerful numbers with a prime factor in the cube cancel exactly. For Theorem~\ref{thm:continuable} we read off the polar parts of the continued correction series at a zero of $\zeta(s)$ by contour integrals; adding a prime $p$ to the vertex multiplies the contribution of a component by approximately $-v(p)$, and averaging over $p$ gives a Vandermonde system with the nodes $-\alpha\in\{1,0,-1\}$, which assigns the whole polar part to the classes with principal exponent $\alpha=-1$.

The proof has a common trunk and two arithmetic branches.
Section~\ref{sec:duality} proves the face criterion and positivity.
Section~\ref{sec:G} treats sparse corrections by finite prime localization;
its direct-density variant is completed after the continuation theorem.
Sections~\ref{sec:layers} and~\ref{sec:vertex-landau} establish the vertex
zero and the pole-transfer mechanism used by the dense branch in
Section~\ref{sec:s7-continuation}. Section~\ref{sec:liouville} tests the
conclusions on the Liouville candidate without assuming its admissibility.
Appendix~\ref{app:contact-quantitative} retains the contact refinements and
the limits of approximate positivity; Appendices~\ref{app:models} and
\ref{app:local} give the analytic and local-factor tools used in the main
proof. The quantitative contact bounds are not additional hypotheses of the
zero-free theorems.

\section{Duality and positivity}\label{sec:duality}

This section proves strong duality (Proposition~\ref{prop:duality}), which yields Theorem~\ref{thm:face}, and the positivity lemma (Lemma~\ref{lem:positivity}): for a face functional with $\Lo(K)\le1$ the vertex profiles $F_k$ are non-negative on $(0,\pi)$ and the Dirichlet series $D_k(s)$ are non-negative on $(1,2)$. Together with the identity \eqref{eq:Dk} for $D_k$, this is the only consequence of $\Lo(K)\le1$ used in Sections~\ref{sec:G}--\ref{sec:s7-continuation}.

Throughout, $\chi$ is the non-principal character modulo $4$, and, except where $N\in\Z$ is stated explicitly for Fourier indices, the letters $N,n,i,j,k,M$ denote odd positive integers; sums over these letters run over odd positive integers.

\subsection{Bell functionals}\label{sec:s2-functionals}
For real $f\in L^\infty(\Tor)$ and $N\in\Z$ let $\hat f(N)=\frac1{2\pi}\int_0^{2\pi}f(t)e^{-iNt}\,dt$, so that $z_N(f)=\frac\pi2\hat f(N)$, and let $\mathcal B$ be the set of real $f\in L^\infty(\Tor)$ with $|f|\le1$ almost everywhere. A \emph{functional} is a bounded real sequence $(\Kh(N))$ indexed by the odd $N\ge1$, acting on $\mathcal B^3$ as in Section~\ref{sec:intro}; let $\|\Kh\|_\infty=\sup_N|\Kh(N)|$. For $f,g,h\in\mathcal B$ the Cauchy--Schwarz inequality and Parseval's identity give
\begin{equation}\label{eq:s2-l1}
\textstyle\sum_{N\in\Z}|\hat f(N)\hat g(N)\hat h(N)|\le\sup_N|\hat f(N)|\cdot\|\hat g\|_{\ell^2}\|\hat h\|_{\ell^2}\le1 .
\end{equation}
Hence the series for $K(f,g,h)$ converges absolutely, $|K(f,g,h)|\le\frac{\pi^3}{16}\|\Kh\|_\infty$, and $K_\ell(f,g,h)\to K(f,g,h)$ for every triple whenever $\Kh_\ell\to\Kh$ coefficientwise and $\sup_\ell\|\Kh_\ell\|_\infty<\infty$.

The convolution $(f*g*h)(x)=\frac1{4\pi^2}\iint f(y)g(z)h(x-y-z)\,dy\,dz$ of $f,g,h\in\mathcal B$ is continuous, with values in $[-1,1]$ and Fourier coefficients $\hat f\hat g\hat h$. For $G\in L^1(\Tor)$ and $F\in L^\infty(\Tor)$ put $\langle G,F\rangle=\frac1{2\pi}\int_0^{2\pi}GF$. For real $G$ and real $F$ with $\hat F\in\ell^1(\Z)$ this is $\sum_{N\in\Z}\hat G(N)\overline{\hat F(N)}$, and we use this sum to define $\langle\mathcal K,F\rangle$ when $(\widehat{\mathcal K}(N))_{N\in\Z}$ is merely bounded. To a functional we attach $\widehat{\mathcal K}(\pm N)=\frac{\pi^3}{16}\Kh(N)$ for odd $N\ge1$ and $\widehat{\mathcal K}(N)=0$ for even $N$. As $\hat f(-N)=\overline{\hat f(N)}$, the frequencies $\pm N$ give $\Kh(N)\Re[z_N(f)z_N(g)z_N(h)]$, so
\begin{equation}\label{eq:s2-conv}
K(f,g,h)=\langle\mathcal K,f*g*h\rangle,\qquad Q(K)=\langle\mathcal K,\cos\rangle .
\end{equation}
For real $\mathcal K\in L^1(\Tor)$ let $\Lo(\mathcal K)=\sup_{\mathcal B^3}|\langle\mathcal K,f*g*h\rangle|$. If $\mathcal K$ is moreover even with only odd frequencies, its coefficients are real, even in $N$ and bounded; then $\Kh=\frac{16}{\pi^3}\widehat{\mathcal K}$ is a functional, \emph{given by} $\mathcal K$, with $\Lo(K)=\Lo(\mathcal K)$.

\subsection{Constructive strong duality}\label{sec:s2-duality}
We use the finite real-tensor definition of $\kappa_3$, equivalent to the
planar GHZ threshold as explained in \cite{GHZ}. Equality of the two
optimisation values admits an elementary constructive proof; it need not be
inferred from a separation theorem for an infinite-dimensional local body.

\begin{proposition}[Constructive duality]\label{prop:duality}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every bounded functional satisfies $Q(K)\le\kappa_3\Lo(K)$.
\item The supremum of $Q(K)$ under $\Lo(K)\le1$ is unchanged if one restricts
to finite Fourier polynomials; in particular it is unchanged on restriction
to real even $L^1$ kernels with only odd frequencies.
\item $\kappa_3=\sup_{\Lo(K)\le1}Q(K)=\sup_{\Lo(K)>0}Q(K)/\Lo(K)$.
\end{enumerate}
\end{proposition}
\begin{proof}
The full $n$-party construction appears in Theorem~\href{https://doi.org/10.5281/zenodo.24293935}{4}
and Lemma~\href{https://doi.org/10.5281/zenodo.24293935}{37} of the GHZ companion~\cite{GHZ}.
We recall the $n=3$ argument to specify the bounded-multiplier class
needed for the separate attainment proof.

Take a finite real Bell tensor $A$ and settings $\theta_{j,r}$ making its
complex value real and nonnegative. Average the tensor evaluated on shifted
responses over $t_1+t_2+t_3=0$, and then over simultaneous reflection. This
produces a bounded multiplier
\[
 \Kh(m)=2(2/\pi)^3\sum_{r_1,r_2,r_3}A_{r_1r_2r_3}
              \cos\bigl(m\textstyle\sum_j\theta_{j,r_j}\bigr)
\]
with $\Lo(K)\le\|A\|_{\pm1}$ and $Q(K)$ equal to the chosen tensor value.
Fourier expansion is justified by \eqref{eq:s2-l1}, or first for smoothed
responses and then by $L^2$ approximation. Thus the multiplier supremum is
at least $\kappa_3$.

Conversely let $\Lo(K)\le1$. For an even $L\ge4$ put
$\theta_r=2\pi(r+1/2)/L$ and shift only the first party's cells and
settings by $\alpha$. The tensor
\[
 A^{\alpha}_{rst}=\frac{(\pi/2)^3}{L^3}
 \sum_{m\ \mathrm{odd}}\Kh(m)\operatorname{sinc}(m\pi/L)^3
       \cos\bigl(m(\theta_r+\theta_s+\theta_t+\alpha)\bigr)
\]
is absolutely convergent and has sign norm at most $\Lo(K)$: its entries
are the multilinear functional on cell indicators, and signs on cells
are bounded step responses. No integrable kernel is being assumed.
In its cosine pairing, discrete orthogonality leaves the aliases
$m=qL\pm1$. Including the midpoint and sinc signs gives
\begin{align*}
 J_L(\alpha)=\frac{\pi^3}{16}\operatorname{sinc}(\pi/L)^3
 \left[\Kh(1)+\sum_{q\ge1}
 \left(\frac{\Kh(qL+1)}{(qL+1)^3}
       -\frac{\Kh(qL-1)}{(qL-1)^3}\right)\cos(qL\alpha)\right].
\end{align*}
Absolute uniform convergence permits averaging over $0\le\alpha\le2\pi/L$.
Thus some origin gives value at least
$Q(K)\operatorname{sinc}(\pi/L)^3$. Letting $L\to\infty$ proves
(a) and the reverse inequality in (c), in a single mesh limit.
A nonzero functional has positive norm by vertex inversion; normalization
proves the ratio statement.

For the finite-support assertion in (b), convolve one response with the
Fej\'er probability kernel of degree $M$. Its first Fourier coefficient
is $1-1/(M+1)$; it contracts the local norm and its first coefficient
converges to one. Hence the finite-support and bounded-multiplier suprema
coincide. Finite Fourier polynomials are $L^1$ kernels; (a) bounds every
bounded multiplier, proving the remaining assertion of (b).
\end{proof}
This proves equality of values, not attainment by a finite polynomial or an
$L^1$ kernel. Attainment in the bounded multiplier class is proved separately
below by coefficient compactness. The general direct cell identity and the
corresponding fixed-origin and rotatable-grid bounds are in \cite{GHZ}.
No claim about zeros of $\zeta$ is used here.

\subsection{Vertices and the proof of Theorem~\ref{thm:face}}\label{sec:s2-face}
The Fourier series $q_1(t)=\frac4\pi\sum_j\chi(j)j^{-1}\cos(jt)$ and $q_n(t)=q_1(nt)$ give $z_N(q_n)=\chi(N/n)\,n/N$ if $n\mid N$ and $z_N(q_n)=0$ otherwise. Since $\chi^3=\chi$,
\begin{equation}\label{eq:s2-vertex}
y(n)=K(q_n,q_n,q_n)=\sum_j\frac{\chi(j)}{j^3}\,\Kh(nj),\qquad\Kh(n)=\sum_k\frac{\mu(k)\chi(k)}{k^3}\,y(nk).
\end{equation}
Indeed, substituting the first formula into the second and collecting the terms with $kj=m$ gives $\sum_m\chi(m)m^{-3}\Kh(nm)\sum_{k\mid m}\mu(k)=\Kh(n)$, the series being absolutely convergent; the same computation in the other order shows that for every bounded $y$ the second formula defines a functional with vertex values $y$. So \eqref{eq:s2-vertex} gives inverse bijections of the bounded sequences on odd numbers.

For $n=1$ the second formula reads $\Kh(1)=\sum_k\mu(k)\chi(k)k^{-3}y(k)$. Since $|y(n)|\le\Lo(K)$, every functional with $\Lo(K)\le1$ satisfies
\[
\Kh(1)\le\sum_k\frac{\mu^2(k)}{k^3}=Z_3:=\prod_{p>2}\Bigl(1+\frac1{p^3}\Bigr)=\frac{840\,\zeta(3)}{\pi^6},\qquad\text{that is,}\qquad Q(K)\le\frac{\pi^3}{16}Z_3=Q(3),
\]
likewise $|\Kh(n)|\le Z_3$ for all $n$, and $\Kh(1)=Z_3$ if and only if $y(k)=\mu(k)\chi(k)$, i.e.\ $Y(k)=\mu(k)$, for all squarefree $k$. As $|Y(n)|=|y(n)|\le\Lo(K)$, a functional with $\Lo(K)\le1$ is a face functional if and only if $Q(K)=Q(3)$. Every face functional has $Q(K)=Q(3)$, and by \eqref{eq:s2-vertex} a face functional amounts to an arbitrary choice of the corrections $Y(n)\in[-1,1]$ at the non-squarefree $n$.

\begin{proof}[Proof of Theorem~\ref{thm:face}]
If $K$ is a face functional with $\Lo(K)\le1$, then $Q(K)=Q(3)$, so $\kappa_3\ge Q(3)$ by Proposition~\ref{prop:duality}(a), and $\kappa_3\le Q(3)$ by the vertex upper bound above and Proposition~\ref{prop:duality}(c). For the converse we prove more: if there are functionals $K_\ell$ with $\Lo(K_\ell)\le1+\delta_\ell$, $0\le\delta_\ell\to0$, and $Q(K_\ell)\to Q(3)$, then a face functional $K$ with $\Lo(K)\le1$ exists. If $\kappa_3=Q(3)$, such $K_\ell$ exist with $\delta_\ell=0$ by Proposition~\ref{prop:duality}(c). The functionals $K'_\ell=K_\ell/(1+\delta_\ell)$ have $\Lo(K'_\ell)\le1$, hence $|\Kh'_\ell(N)|\le Z_3$, and by a diagonal argument a subsequence converges coefficientwise to a functional $K$. Along it $K'_\ell(f,g,h)\to K(f,g,h)$ for every triple, so $\Lo(K)\le1$ and $Q(K)=\lim Q(K'_\ell)=Q(3)$; by the equality case, $K$ is a face functional.
\end{proof}

\subsection{Contact slack before the arithmetic step}\label{sec:contact-slack}
For fixed $f,g$ put
\[
 T_{f,g}(t)=\frac\pi2\Re\sum_{m\ {\rm odd}}\Kh(m)z_m(f)z_m(g)e^{-imt}.
\]
The series is uniformly absolutely convergent, and
$K(f,g,h)=\int hT_{f,g}\,dm$. Therefore
$\Lo(K)=\sup_{f,g}\|T_{f,g}\|_1$: choose $h=\sgn T_{f,g}$.
For an odd $k$, write $T=T_{q_k,q_k}$ and let $s\in\{-1,1\}$. The identity
\begin{equation}\label{eq:quantitative-contact-slack}
 \int(-s q_kT)_+\,dm=\tfrac12\bigl(\|T\|_1-sy(k)\bigr)
\end{equation}
is immediate from $|u|-u=2(-u)_+$. In particular,
\[
 \Lo(K)\le1+\varepsilon,\quad sy(k)\ge1-\delta
 \quad\Longrightarrow\quad
 \int(-s q_kT)_+\,dm\le(\varepsilon+\delta)/2.
\]
If $\Lo(K)\le1$ and $k$ is squarefree, the vertex inverse also gives
\[
 \int(-\mu(k)\chi(k)q_kT)_+\,dm
 \le\frac{k^3}{2(\pi^3/16)}\,[Q(3)-Q(K)].
\]
Indeed the corresponding contact deficit is one nonnegative summand of
$[Q(3)-Q(K)]/(\pi^3/16)$, with weight $k^{-3}$.
This controls a fixed low-frequency profile, not all frequencies uniformly.
At an exact admissible contact the negative part vanishes, so
$s q_kT\ge0$ almost everywhere. This is the local geometric fact that
produces the nonnegative profiles below. An approximate unweighted bound
alone does not control a singular Mellin weight and gives no approximate
version of the zero-free-region theorem.

Appendix~\ref{app:contact-quantitative} states the extra endpoint control
needed for a weighted estimate on an approximate contact. The exact
positivity argument below does not assume that stronger control and does not
infer it from an unweighted $L^1$ error.

\subsection{Positivity of vertex profiles}\label{sec:s2-positivity}
Let $B(n)=\chi(n)\Kh(n)$. The \emph{vertex profile} at $k$ and its Dirichlet series are
\[
F_k(x)=Y(k)\sum_j\frac{B(kj)}{j^2}\,\sin(jx),\qquad D_k(s)=Y(k)\sum_j\frac{B(kj)}{j^s}\quad(\Re s>1).
\]
Multiplying the second formula of \eqref{eq:s2-vertex} by $\chi(n)$ gives
\begin{equation}\label{eq:s2-BY}
\textstyle B(n)=\sum_i\mu(i)i^{-3}\,Y(ni).
\end{equation}
The profile $F_k$ is continuous and odd, and $F_k(x+\pi)=-F_k(x)$. For $-1<\Re w<0$ and $x>0$ let $K_w(x)=\sum_{m\ge0}(-1)^m(x+m\pi)^{w-1}$ (absolutely convergent).

\begin{lemma}[Positivity lemma]\label{lem:positivity}
Let $K$ be a functional and let $k$ be odd.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $x>0$, $|F_k(x)|\le|Y(k)|\,\|\Kh\|_\infty\min\{\pi^2/8,\ x(3+\log^+(1/x))\}$. For $w\in\C$ with $-1<\Re w<0$ and $s=2+w$,
\begin{equation}\label{eq:s2-mellin}
\Gamma(w)\sin\frac{\pi w}{2}\;D_k(s)=\int_0^\infty F_k(x)\,x^{w-1}\,dx=\int_0^\pi F_k(x)K_w(x)\,dx,
\end{equation}
both integrals converging absolutely; they are holomorphic in $w$ in this strip. For real $w\in(-1,0)$ one has $\Gamma(w)\sin(\pi w/2)>0$ and $K_w>0$ on $(0,\infty)$.
\item If $K$ is a face functional with $\Lo(K)\le1$ and $k$ is squarefree, then $F_k(x)\ge0$ for $0<x<\pi$ and $D_k(s)\ge0$ for $1<s<2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is proved in Appendix~\ref{app:models}. For~(b), note that $|y(k)|=|Y(k)|=|\mu(k)|=1$. Since $z_N(q_k)^2=j^{-2}$ for $N=kj$, $z_N(q_k)=0$ for $k\nmid N$, and $\Re z_N(h)=\frac14\int_0^{2\pi}h(t)\cos(Nt)\,dt$,
\[
K(q_k,q_k,h)=\frac14\int_0^{2\pi}hH_k,\qquad H_k(t)=\sum_j\frac{\Kh(kj)}{j^2}\cos(kjt)\qquad(h\in\mathcal B),
\]
with $H_k$ continuous. Here $T=(\pi/2)H_k$. Applying
\eqref{eq:quantitative-contact-slack} with $s=y(k)=\pm1$ gives
$y(k)q_kH_k\ge0$ almost everywhere. For $x\in(0,\pi)$ and $t=(\pi/2-x)/k$ we have $q_k(t)=1$ and $\cos(kjt)=\chi(j)\sin(jx)$; since $Y(k)B(kj)=\chi(j)y(k)\Kh(kj)$, this gives $y(k)q_k(t)H_k(t)=F_k(x)$. If $F_k(x^*)<0$ for some $x^*\in(0,\pi)$, then $F_k<0$ near $x^*$ on an interval, contradicting the almost-everywhere nonnegativity. Hence $F_k\ge0$ on $(0,\pi)$. For $1<s<2$ put $w=s-2\in(-1,0)$; by~(a) the right-hand side of \eqref{eq:s2-mellin} is non-negative and $\Gamma(w)\sin(\pi w/2)>0$, so $D_k(s)\ge0$.
\end{proof}

The sign condition would be uninformative for a zero profile. The contact
value fixes its mass exactly, ruling out that possibility without an
additional analytic assumption. This is also the normalization used by the
quantitative refinements in Appendix~\ref{app:contact-quantitative}.
\begin{lemma}[The mass of a vertex profile]\label{lem:profile-mass}
For every bounded real multiplier and odd $k$,
\[
 F_k(\pi-x)=F_k(x),\qquad
 \int_0^\pi F_k(x)\,dx=2Y(k)^2.
\]
In particular, at an admissible squarefree face contact,
$F_k(x)\,dx/2$ is a symmetric probability measure on $(0,\pi)$,
with mean $\pi/2$; the profile is not identically zero.
\end{lemma}
\begin{proof}
All sine frequencies are odd. Uniform absolute convergence permits
integration term by term, and $\int_0^\pi\sin(jx)\,dx=2/j$.
The forward vertex relation gives
$\sum_j B(kj)j^{-3}=Y(k)$, proving the mass identity.
Positivity follows from Lemma~\ref{lem:positivity} and $Y(k)^2=1$
at the indicated contact.
\end{proof}

Finally, substituting \eqref{eq:s2-BY} into $D_k$ and collecting the terms with $ij=M$ (the series $\sum_{i,j}i^{-3}j^{-\Re s}|Y(kij)|$ converges), we obtain for $\Re s>1$ the identity that turns Lemma~\ref{lem:positivity}(b) into sign conditions on Dirichlet series in the vertex values, the prefactor being $Y(k)=\mu(k)$ for a face functional and squarefree $k$:
\begin{equation}\label{eq:Dk}
D_k(s)=Y(k)\sum_M\frac{Y(kM)\,\vartheta_s(M)}{M^s},\qquad\vartheta_s(M)=\sum_{i\mid M}\mu(i)\,i^{s-3}=\prod_{p\mid M}\bigl(1-p^{s-3}\bigr).
\end{equation}

\section{Sparse corrections and zeros of \texorpdfstring{$\zeta(s)$}{zeta(s)}}\label{sec:G}

In this section we prove Theorem~\ref{thm:G} and Corollary~\ref{cor:G}; the variant for the density of the vertex values (Proposition~\ref{prop:ydensity}) is proved in Section~\ref{sec:vertex-landau}. The central statement is the localisation identity (Proposition~\ref{prop:localisation}): for a finite set $S$ of primes, a combination of the vertex series at the divisors of $Q_S=\prod_{q\in S}q$ equals the Euler product $P(s)$, whose poles are the zeros of $\zeta(s)$, times a zero-free factor and a Dirichlet series $R_S(s)$ free of the corrections at the squares of the primes of $S$.

Throughout this section and Appendix~\ref{app:local} the letters $d,e,g,i,j,k,m,M,n$ denote odd positive integers and $p,q,r$ odd primes; sums and products over these letters are restricted accordingly. We write $\NS$ for the set of odd non-squarefree numbers, $\ord_q(n)$ for the exponent of $q$ in $n$, $\omega(n)$ and $\tau(n)$ for the number of prime factors and of divisors of $n$, and $\sigma=\Re s$. For a finite set $S$ of odd primes, $Q_S=\prod_{q\in S}q$ and, as in the introduction, $\NS_S$ is the set of $n\in\NS$ not divisible by $q^2$ for any $q\in S$. The vertex profiles $F_k$ and the vertex series $D_k$ are those of Section~\ref{sec:s2-positivity}, with $B(n)=\chi(n)\Kh(n)$ and $D_k(s)=Y(k)\sum_jB(kj)j^{-s}=Y(k)\sum_MY(kM)\vartheta_s(M)M^{-s}$ for $\sigma>1$, by \eqref{eq:Dk}.

\subsection{The localisation identity}
By Section~\ref{sec:s2-face}, every bounded real function $Y$ on the odd numbers is the vertex function of exactly one functional $K$, namely the one with $B(n)=\sum_i\mu(i)i^{-3}Y(ni)$. We encode the corrections by $\alpha=Y*1$, so that $Y=\mu*\alpha$. Since divisors of squarefree numbers are squarefree and $\mu*1$ is the indicator function of $\{1\}$, $Y=\mu$ on squarefree numbers if and only if $\alpha(1)=1$ and $\alpha(n)=0$ for squarefree $n>1$; and $|Y|\le1$ gives $|\alpha(n)|\le\tau(n)$. Thus a face functional amounts to a choice of $\alpha$ on $\NS$ with $|\mu*\alpha|\le1$, and $\sigma^*(K)\le1$ always.

For an odd prime $q$ put
\[
E_q(s)=1-q^{-s}+q^{-3},\qquad \vartheta_q(s)=1-q^{s-3},\qquad \ell_q(s)=\frac{\vartheta_q(s)\,(1-q^{-s})}{E_q(s)},
\]
so that $E_q=1-q^{-s}\vartheta_q$. For $\sigma>0$ we have $|q^{-s}|<1<1+q^{-3}$, so $E_q$ has no zeros and $\ell_q$ is holomorphic in this half-plane. Let $P(s)=\prod_qE_q(s)$, an absolutely convergent product for $\sigma>1$, and for a finite set $S$ of odd primes let $W_S(s)=\prod_{q\in S}(1+q^{-3})/E_q(s)$, which is holomorphic and zero-free in $\sigma>0$.

\begin{proposition}[Localisation identity]\label{prop:localisation}
Let $K$ be a face functional and $S$ a finite set of odd primes. For $e\in\NS_S$ write $e=e_Se'$ with $e_S=(e,Q_S)$, so that $e_S$ is squarefree and $(e',Q_S)=1$, and put
\[
b_e(S;s)=\alpha(e)\,\frac{\mu(e_S)}{\prod_{q\mid e_S}(q^3+1)}\;{e'}^{-s}\prod_{q\mid e'}\ell_q(s),\qquad R_S(s)=1+\sum_{e\in\NS_S}b_e(S;s).
\]
For $\sigma>1$ the series $R_S(s)$ converges absolutely, and
\begin{equation}\label{eq:s3-loc}
\sum_{g\mid Q_S}g^{-s}D_g(s)=P(s)\,W_S(s)\,R_S(s).
\end{equation}
In particular, $R_S-1$ involves only the values of $\alpha$ at numbers not divisible by $q^2$ for any $q\in S$.
\end{proposition}

The proof (Appendix~\ref{app:local}) is a local computation. If $q^2\mid e$ and $q\nmid g$, the local factor of $\alpha(e)$ at $q$ for the vertex $gq$ is $q^{s}$ times that for $g$, while on the left of \eqref{eq:s3-loc} the vertex series at $g$ and $gq$ carry the coefficients $\mu(g)g^{-s}$ and $-q^{-s}\mu(g)g^{-s}$; so the two contributions of $\alpha(e)$ cancel, and at the primes $q\in S$ with $q^2\nmid e$ the factor $E_q(s)$ is replaced by a constant. Finiteness of $S$ is essential: for $S$ the set of all odd primes one would formally get $R_S=1$ and $PW_S=\prod_q(1+q^{-3})$, and the zeros of $\zeta(s)$ would disappear.

The zeros of $\zeta(s)$ enter through $P(s)$. For $\sigma>1$ we have $E_q(s)=(1-q^{-s})\bigl(1+q^{-3}/(1-q^{-s})\bigr)$ and $\prod_q(1-q^{-s})=\bigl((1-2^{-s})\zeta(s)\bigr)^{-1}$, hence
\begin{equation}\label{eq:s3-P}
P(s)=\frac{H_0(s)}{(1-2^{-s})\,\zeta(s)},\qquad H_0(s)=\prod_q\Bigl(1+\frac{q^{-3}}{1-q^{-s}}\Bigr).
\end{equation}
\begin{lemma}[Euler factor in the positive half-plane]
\label{lem:Euler-half-plane}
The product $H_0$ is holomorphic and zero-free on $\Re s>0$.
Consequently \eqref{eq:s3-P} continues $P$ meromorphically to that half-plane;
its poles are exactly the zeros of $\zeta$, with their multiplicities,
and $P$ has a simple zero at $s=1$.
\end{lemma}
\begin{proof}
For every $\sigma_0>0$,
\[
 \sum_{q>2}\frac{q^{-3}}{1-q^{-\sigma_0}}<\infty.
\]
This bounds the perturbations of the factors uniformly on
$\Re s\ge\sigma_0$ and proves local uniform convergence.
Each individual factor equals $E_q(s)/(1-q^{-s})$ and is nonzero:
$|q^{-s}|<1<1+q^{-3}$ when $\Re s>0$.
The nonvanishing infinite product theorem therefore applies after removing
finitely many factors, all themselves nonzero. No bound by $1/2$ for
every individual perturbation is required. The denominator
$1-2^{-s}$ is also nonzero here, proving the claims about $P$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:G}}
We first bound the terms of $R_S$.

\begin{lemma}[Majorant]\label{lem:majorant}
Let $0<\sigma_0\le2$ and $A=8/\bigl(3(1-3^{-\sigma_0})\bigr)$. For every odd prime $q$ and $\sigma_0\le\sigma\le2$ one has $|\ell_q(s)|\le A$. Consequently, for every finite set $S$ of odd primes, every $e\in\NS_S$ and $\sigma_0\le\sigma\le2$,
\begin{equation}\label{eq:s3-majorant}
|b_e(S;s)|\le|\alpha(e)|\,A^{\omega(e)}\,e^{-\sigma_0}.
\end{equation}
\end{lemma}

\begin{proof}
For $\sigma_0\le\sigma\le2$ we have $|1-q^{s-3}|\le1+q^{-1}\le\frac43$, $|1-q^{-s}|\le2$ and $|E_q(s)|\ge1+q^{-3}-q^{-\sigma}>1-3^{-\sigma_0}$, which gives $|\ell_q(s)|\le A$. In $b_e(S;s)$ the factor ${e'}^{-s}\prod_{q\mid e'}\ell_q(s)$ is therefore at most $A^{\omega(e')}{e'}^{-\sigma_0}$ in absolute value, and the constant factor is at most $e_S^{-3}\le e_S^{-\sigma_0}$. Since $A>1$, this proves \eqref{eq:s3-majorant}.
\end{proof}

The abscissa $\sigma^*(K)$ is defined without the weight $A^{\omega(e)}$, and this makes no difference: since $2^{\omega(e)}\le\tau(e)\ll_\eps e^{\eps}$, we have $A^{\omega(e)}\ll_{A,\eps}e^{\eps}$, so that the convergence of $\sum_{e\in\NS_{\mathcal P}}|\alpha(e)|e^{-\sigma'}$ for some $\sigma'<\sigma_0$ implies
\begin{equation}\label{eq:s3-weighted}
\sum_{e\in\NS_{\mathcal P}}|\alpha(e)|\,A^{\omega(e)}\,e^{-\sigma_0}<\infty .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:G}]
Let $K$ be a face functional with $\Lo(K)\le1$, and suppose that $\zeta(\rho)=0$ with $\Re\rho>\max(\sigma^*(K),0)$. Then $\Re\rho<1$, since $\zeta(s)\ne0$ for $\Re s\ge1$~\cite[Ch.~13]{Dav2}. Choose $\sigma_0$ with $\max(\sigma^*(K),0)<\sigma_0<\Re\rho$. By the definition of $\sigma^*(K)$ there are a finite set $\mathcal P$ of odd primes and a number $\sigma'<\sigma_0$ with $\sum_{e\in\NS_{\mathcal P}}|\alpha(e)|e^{-\sigma'}<\infty$, so \eqref{eq:s3-weighted} holds with $A$ as in Lemma~\ref{lem:majorant}. Let $S\supseteq\mathcal P$ be a finite set of odd primes; then $\NS_S\subseteq\NS_{\mathcal P}$.

Put $\Phi_S(x)=\sum_{g\mid Q_S}g^{-2}F_g(gx)$ for $x>0$. Every $g\mid Q_S$ is squarefree, so $F_g\ge0$ on $(0,\pi)$ by Lemma~\ref{lem:positivity}, and hence $\Phi_S\ge0$ on $(0,\pi/Q_S)$. This is the only place where the hypothesis $\Lo(K)\le1$ is used. By Section~\ref{sec:duality} (see Appendix~\ref{app:models}), each $F_g$ is bounded, $F_g(x)=O(x\log(2/x))$ as $x\to0^+$, and $\int_0^\infty F_g(x)x^{w-1}\,dx=\Gamma(w)\sin(\pi w/2)\,D_g(2+w)$ for $-1<\Re w<0$. The substitution $x\mapsto gx$ and \eqref{eq:s3-loc} give, for $-1<\Re w<0$ and $s=2+w$,
\[
M_S(w):=\int_0^\infty\Phi_S(x)\,x^{w-1}\,dx=\Gamma(w)\sin\frac{\pi w}2\,P(s)\,W_S(s)\,R_S(s)=:G_S(w).
\]

Normal convergence on the open strip follows by applying
Lemma~\ref{lem:majorant} on each closed substrip strictly inside it.
Equivalently, when a boundary neighbourhood is needed, choose an intermediate
abscissa between $\sigma'$ and $\sigma_0$ in \eqref{eq:s3-weighted}.
The function $G_S$ is meromorphic in the strip $\sigma_0-2<\Re w<0$: by \eqref{eq:s3-majorant} and \eqref{eq:s3-weighted} the series $R_S(s)$ of functions holomorphic in $\sigma>0$ converges absolutely and uniformly for $\sigma_0\le\sigma\le2$, $W_S$ is holomorphic for $\sigma>0$, $P$ is meromorphic for $\sigma>0$ by \eqref{eq:s3-P}, and in $-2<\Re w<0$ the function $\Gamma(w)\sin(\pi w/2)$ has no zeros and only a simple pole at $w=-1$. The poles of $G_S$ lie at points $\rho'-2$ with $\zeta(\rho')=0$, and $G_S$ is holomorphic at every real point of the strip: $\zeta(s)\ne0$ for $s>1$ and for $0<s<1$, where $(1-2^{1-s})\zeta(s)=\sum_{n\ge1}(-1)^{n-1}n^{-s}>0$, and at $w=-1$ the pole of $\Gamma$ is cancelled by the simple zero of $P$ at $s=1$.

We now apply Landau's theorem. Fix $x_0\in(0,\pi/Q_S)$ and split $M_S=L+T$, where $L$ and $T$ are the integrals over $(0,x_0)$ and $(x_0,\infty)$. Since $\Phi_S$ is bounded, $T$ is holomorphic in $\Re w<0$. The substitution $x=x_0/u$ gives $L(w)=x_0^{w}\Psi(1+w)$ with $\Psi(z)=\int_1^\infty\Phi_S(x_0/u)\,u^{-z}\,du$, where $u\mapsto\Phi_S(x_0/u)$ is continuous, bounded and non-negative on $[1,\infty)$. Let $\sigma_c$ be the infimum of the real $\sigma$ for which $\Psi(\sigma)$ converges; then $\sigma_c\le0$ because $\Phi_S(x)=O(x\log(2/x))$. By Landau's theorem \cite[Lemma~15.1]{MV}, $\Psi$ is holomorphic in $\Re z>\sigma_c$ but cannot be continued analytically to a neighbourhood of $z=\sigma_c$. On the other hand, $\Psi(z)=x_0^{1-z}\bigl(G_S(z-1)-T(z-1)\bigr)$ for $0<\Re z<1$, and the right-hand side is meromorphic in $\sigma_0-1<\Re z<1$ and holomorphic near every point of the real segment $(\sigma_0-1,1)$. By uniqueness of continuation it coincides with $\Psi$ in $\max(\sigma_c,\sigma_0-1)<\Re z<1$ outside its poles. If $\sigma_c>\sigma_0-1$, it would therefore continue $\Psi$ analytically to a neighbourhood of $\sigma_c$, which is impossible. Hence $\sigma_c\le\sigma_0-1$, so $M_S=L+T$ is holomorphic in $\sigma_0-2<\Re w<0$ and coincides there with $G_S$ outside the poles of $G_S$; all singularities of $G_S$ in this strip are removable.

At $w=\rho-2$, which lies in this strip, $\Gamma(w)\sin(\pi w/2)$, $H_0(\rho)$, $1-2^{-\rho}$ and $W_S(\rho)$ are finite and non-zero, while $P$ has a pole at $\rho$ by \eqref{eq:s3-P}. Since $G_S$ is holomorphic at $\rho-2$, we get $R_S(\rho)=0$ for every finite $S\supseteq\mathcal P$.

Finally, let $S_N=\mathcal P\cup\{q\le N\}$, so that $R_{S_N}(\rho)=1+\sum_{e\in\NS_{\mathcal P}}\mathbf 1_{\NS_{S_N}}(e)\,b_e(S_N;\rho)$. Every $e\in\NS$ is divisible by some $q^2$, and then $e\notin\NS_{S_N}$ for $N\ge q$; thus each term tends to $0$. By \eqref{eq:s3-majorant} with $\sigma=\Re\rho$, each term is bounded by $|\alpha(e)|A^{\omega(e)}e^{-\sigma_0}$ independently of $N$, and these bounds are summable by \eqref{eq:s3-weighted}. By dominated convergence $R_{S_N}(\rho)\to1$, which contradicts $R_{S_N}(\rho)=0$. Hence $\zeta(s)\ne0$ for $\Re s>\max(\sigma^*(K),0)$, which proves the theorem.
\end{proof}

\subsection{The density of the vertex values}\label{sec:s3-ydensity}
The abscissa $\sigma^*(K)$ measures the corrections through $\alpha=Y*1$. The density of the corrections themselves,
\[
\sigma_y(K):=\inf\Bigl\{\sigma\in\R:\ \sum_{n\in\NS}|Y(n)|\,\tau(n)\,n^{-\sigma}<\infty\Bigr\},
\]
with $\sigma_y(K)=-\infty$ if $Y=0$ on $\NS$, gives a second zero-free half-plane; since $|Y|\le1$, we have $\sigma_y(K)\le1$.

\begin{proposition}[Density of the vertex values]\label{prop:ydensity}
Let $K$ be a face functional with $\Lo(K)\le1$. Then $\zeta(s)\ne0$ for $\Re s>\max\bigl(\sigma_y(K),0\bigr)$.
\end{proposition}

Here the zeros of $\zeta$ enter the single vertex series $D_1=P+R_1$ through a sum, where $R_1(s)=\sum_{M\in\NS}Y(M)\vartheta_s(M)M^{-s}$ converges absolutely for $\Re s>\sigma_y(K)$, and no localisation is needed. The Landau argument requires in addition that $D_1$ vanish at $s=1$, since otherwise the Mellin transform of $F_1$ has a real pole at $w=-1$; this holds for every face functional with $\Lo(K)\le1$ (Lemma~\ref{lem:slopes}). The proof is given in Section~\ref{sec:vertex-landau}, where the proposition is the simplest case of a statement about analytic continuations of $R_1$ (Theorem~\ref{thm:vertex-landau} and Corollary~\ref{cor:transfer}).

\begin{remark}\label{rem:s3-densities}
The abscissae $\sigma^*(K)$ and $\sigma_y(K)$ are incomparable. If $Y(q^2)=c_q$ for every odd prime $q$ and $Y=0$ on all other non-squarefree numbers, then $\alpha(q^2m)=c_q$ for every squarefree $m$ with $q\nmid m$, because the squarefree divisors of $q^2m$ contribute $\sum_{d\mid qm}\mu(d)=0$; hence $\sigma^*(K)=1$ as soon as $c_q\ne0$ for infinitely many $q$, whereas $\sum_{n\in\NS}|Y(n)|\tau(n)n^{-\sigma}=3\sum_q|c_q|q^{-2\sigma}$ gives $\sigma_y(K)\le\frac12$. Conversely, the Liouville functional has $\sigma^*(K)=\frac12$ and $\sigma_y(K)=1$ (Proposition~\ref{prop:liouville}).
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:G}]
The function $\zeta(s)$ has zeros in the strip $0<\sigma<1$ \cite[Ch.~IX]{Tit}, and by the functional equation and $\zeta(\bar s)=\overline{\zeta(s)}$ the map $\rho\mapsto1-\bar\rho$ permutes them; hence there is a zero with $\Re\rho\ge\frac12$. Let $\sigma_\flat(K)=\min(\sigma^*(K),\sigma_y(K))$. By Theorem~\ref{thm:G} and Proposition~\ref{prop:ydensity}, $\Lo(K)\le1$ implies $\zeta(s)\ne0$ for $\Re s>\max(\sigma_\flat(K),0)$. If $\sigma_\flat(K)<\frac12$ and $\Lo(K)\le1$, the zero with $\Re\rho\ge\frac12$ lies in this half-plane, which is impossible; hence $\Lo(K)>1$. If $\sigma_\flat(K)=\frac12$ and $\Lo(K)\le1$, then $\zeta(s)\ne0$ for $\Re s>\frac12$, and by the same symmetry for $0<\Re s<\frac12$, which is the Riemann hypothesis.
\end{proof}

The cutoff $0$ reflects the positive half-plane of Lemma~\ref{lem:Euler-half-plane}. No arbitrary positive safety cutoff is needed. This does not strengthen Corollary~\ref{cor:G} into an unconditional RH statement and makes no assertion of a natural boundary on $\Re s=0$.

\subsection{Examples}

\begin{example}[Multiplicative corrections]\label{ex:s3-multiplicative}
Let $Y$ be multiplicative with $|Y|\le1$ and $Y(p)=-1$ for every $p$. Then $Y=\mu$ on squarefree numbers, and $\alpha=Y*1$ is multiplicative with $\alpha(p)=0$ and $|\alpha(p^b)|\le b+1$. Hence $\alpha$ is supported on $1$ and the powerful numbers, $\sum_{e\in\NS}|\alpha(e)|e^{-\sigma}\le\prod_q\bigl(1+\sum_{b\ge2}(b+1)q^{-b\sigma}\bigr)<\infty$ for $\sigma>\frac12$, and $\sigma^*(K)\le\frac12$; by Corollary~\ref{cor:G}, $\Lo(K)\le1$ implies the Riemann hypothesis.
\end{example}

\begin{proposition}\label{prop:strip}
Let $\gamma>0$, let $p_1=3<p_2=5<\cdots$ be the odd primes, and put $C_\gamma=\sup_{\nu\ge1}\nu\,(p_1\cdots p_\nu)^{-\gamma}$. Then $C_\gamma<\infty$. Let $0<c_0\le1/C_\gamma$, and define $\alpha$ by $\alpha(1)=1$, by
\[
\alpha(p^2m)=c_0\,(p^2m)^{-\gamma}\qquad\text{for every odd prime $p$ and every squarefree $m$ with $p\nmid m$},
\]
and by $\alpha(n)=0$ for all other $n$. Then $Y=\mu*\alpha$ is the vertex function of a face functional $K$, and $\sigma^*(K)=1-\gamma$. In particular, if $0<\gamma<\frac12$ and $\Lo(K)\le1$, then $\zeta(s)\ne0$ for $\Re s>1-\gamma$; for $\gamma>\frac12$, Corollary~\ref{cor:G} gives $\Lo(K)>1$, and for $\gamma=\frac12$ it gives the Riemann hypothesis if $\Lo(K)\le1$.
\end{proposition}

\begin{proof}
Since $\nu\,(p_1\cdots p_\nu)^{-\gamma}\le\nu\,3^{-\gamma\nu}\to0$, we have $C_\gamma<\infty$. For a prime $r$ let $f_r(m)=m^{-\gamma}$ for squarefree $m$ prime to $r$ and $f_r(m)=0$ otherwise, and let $\alpha_r(n)=r^{-2\gamma}f_r(n/r^2)$ if $r^2\mid n$ and $\alpha_r(n)=0$ otherwise; then $\alpha=\delta+c_0\sum_r\alpha_r$, with $\delta$ the indicator function of $\{1\}$, and $Y=\mu+c_0\sum_r\mu*\alpha_r$. Here $(\mu*\alpha_r)(n)=r^{-2\gamma}(\mu*f_r)(n/r^2)$ if $r^2\mid n$ and $(\mu*\alpha_r)(n)=0$ otherwise. The multiplicative function $\mu*f_r$ takes, for $p\ne r$, the values $p^{-\gamma}-1$, $-p^{-\gamma}$, $0$ at $p$, $p^2$, $p^a$ ($a\ge3$), and the values $-1$, $0$ at $r$, $r^a$ ($a\ge2$). Hence $Y=\mu$ on squarefree numbers and $|(\mu*\alpha_r)(n)|\le\prod_{p^2\mid n}p^{-\gamma}$; if $n\in\NS$ and $\nu\ge1$ is the number of primes $r$ with $r^2\mid n$, then
\[
|Y(n)|\le c_0\,\nu\prod_{p^2\mid n}p^{-\gamma}\le c_0\,\nu\,(p_1\cdots p_\nu)^{-\gamma}\le c_0C_\gamma\le1 ,
\]
so $Y$ is the vertex function of a face functional. For a finite set $\mathcal P$ of odd primes, $p^2m$ lies in $\NS_{\mathcal P}$ if and only if $p\notin\mathcal P$, so that $\sum_{e\in\NS_{\mathcal P}}|\alpha(e)|e^{-\sigma}=c_0\sum_{p\notin\mathcal P}p^{-2(\gamma+\sigma)}\prod_{q\ne p}(1+q^{-(\gamma+\sigma)})$, which is finite if and only if $\gamma+\sigma>1$. Hence $\sigma^*(K)=1-\gamma$, and the last assertions follow from Theorem~\ref{thm:G}, since $1-\gamma>\frac12$ for $\gamma<\frac12$, and from Corollary~\ref{cor:G}.
\end{proof}

\section{The vertex formula and the vanishing of the vertex series at \texorpdfstring{$s=1$}{s=1}}\label{sec:layers}

In this section we write the vertex series of an arbitrary face functional through its corrections at the powerful numbers (Proposition~\ref{prop:layer-vertex}), and we show that every vertex series tends to $0$ as $s\downarrow1$ if $\Lo(K)\le1$ (Lemma~\ref{lem:slopes}), by averaging the positivity of Lemma~\ref{lem:positivity} over a cube of vertices (Lemma~\ref{lem:FB}). Both results are used in Sections~\ref{sec:vertex-landau} and~\ref{sec:s7-continuation}.

Throughout, all integers are odd, $p$ and $q$ denote odd primes, $\omega(n)$ is the number of prime factors of $n$, and $\sumb$ denotes a sum over squarefree numbers. As in Section~\ref{sec:G}, $E_p(s)=1-p^{-s}+p^{-3}$ and $P(s)=\prod_pE_p(s)$; for squarefree $k$ we put $P_k(s):=\prod_{p\nmid k}E_p(s)$, and $\varpi_s(m):=\prod_{p\mid m}(p^{-s}-p^{-3})$ for squarefree $m$, so that $E_p=1-\varpi_s(p)$.

\subsection{Layers}\label{sec:s4-types}

A number $B>1$ is \emph{powerful} if $p^2\mid B$ for every prime $p\mid B$; we write $a_p\ge2$ for the exponent of $p$ in $B$. Every $n$ is uniquely of the form $n=Bd$, where $B$ is powerful or $B=1$, $d$ is squarefree and $(d,B)=1$. For a face functional $K$ we have $Y=\mu$ on the squarefree numbers, and the corrections are the functions
\[
y_B(d):=Y(Bd)\qquad(d\text{ squarefree},\ (d,B)=1),
\]
one for each powerful $B$. We call $y_B$ the \emph{layer} at $B$; the face condition gives $|y_B|\le1$. Let $\mathfrak P$ be the set of powerful $B$ with $y_B\not\equiv0$. Squarefree numbers $j$, and finite sets of primes, are identified with each other; for squarefree $k$ we write $k_B:=k/(k,B)$.

\begin{definition}\label{def:s4-layer}
The layer at $B$ is a \emph{quasi-character layer of type $v_B$} if
\[
y_B(d)=\theta_B\,\Re\bigl(\eta_B\,v_B(d)\bigr)\qquad(d\text{ squarefree},\ (d,B)=1),
\]
where $\theta_B\in\R$, $|\eta_B|=1$, and $v_B$ is a function on the primes $p\nmid B$ with $|v_B(p)|\le1$, extended multiplicatively to the squarefree numbers prime to $B$. The type is \emph{real} if $v_B$ is real-valued; then $y_B=\theta_B(\Re\eta_B)v_B$, and we normalise $\eta_B=1$.
\end{definition}

\subsection{Local weights and the action at a prime}\label{sec:s4-weights}

For $s\ge1$, primes $p$ and an exponent $a\ge2$ we put
\begin{gather*}
\psi_s(p):=\frac{\varpi_s(p)}{E_p(s)},\qquad c_p(s):=\frac{p^{-s}}{E_p(s)},\qquad \varkappa_p(s):=p^sE_p(s),\\
g_p^{(a)}(s):=\frac{p^{-as}(1-p^{s-3})}{E_p(s)},\qquad h_p^{(a)}(s):=\varkappa_p(s)\,g_p^{(a)}(s)=p^{-(a-1)s}(1-p^{s-3}).
\end{gather*}
Then $1+\psi_s(p)=1/E_p(s)$ and $c_p(s)\varkappa_p(s)=1$. Since $1-p^{-1}\le E_p(s)\le1$ and $c_p(s)=(p^s-1+p^{s-3})^{-1}$ decreases in $s$, we have for $1\le s\le3$
\begin{equation}\label{eq:s4-weights}
0\le\psi_s(p)\le\tfrac1{p-1},\qquad 0<c_p(s)\le c_p(1)<\tfrac12,\qquad 0\le g_p^{(a)}(s)\le\tfrac32\,p^{-a},\qquad 0\le h_p^{(a)}(s)\le p^{-(a-1)}.
\end{equation}
Moreover $\psi_s(p)$ and $c_p(s)$ equal $p^{-s}+O(p^{-2})$ uniformly for $1\le s\le3$. Since $c_p(1)=p^{-1}+O(p^{-2})$, Mertens' theorem gives, uniformly for $1\le s\le3$ and $N\ge3$,
\begin{equation}\label{eq:s4-mertens}
\prod_{p\le N}\bigl(1+c_p(s)\bigr)\ll\log N.
\end{equation}
For powerful $B$ and squarefree $k$ the \emph{weight of $B$ at the vertex $k$} is
\[
G_B(k;s):=\prod_{p\mid B,\ p\nmid k}g_p^{(a_p)}(s)\prod_{p\mid B,\ p\mid k}\bigl(-h_p^{(a_p)}(s)\bigr).
\]
By \eqref{eq:s4-weights}, a prime $p\mid B$ contributes to $|G_B(k;s)|$ at most $\frac32p^{-a_p}$ if $p\nmid k$ and at most $p^{-(a_p-1)}$ if $p\mid k$, and $\sum_{a\ge2}p^{-a}=1/(p(p-1))$, $\sum_{a\ge2}p^{-(a-1)}=1/(p-1)$. Hence, for $1\le s\le3$,
\begin{equation}\label{eq:n4-majorant}
\sum_B|G_B(k;s)|\le\prod_{p\mid k}\frac p{p-1}\prod_{p\nmid k}\Bigl(1+\frac3{2p(p-1)}\Bigr)\ll\bigl(\tfrac32\bigr)^{\omega(k)},\qquad
\sum_{\substack{B:\ q\mid B\\\text{for some }q>N}}|G_B(k;s)|\ll\frac{(3/2)^{\omega(k)}}{N\log N},
\end{equation}
the second bound for $N\ge3$ not less than the prime factors of $k$; it follows from the first, because the $B$ divisible by $q$ contribute at most $\frac32(q(q-1))^{-1}$ times the product, and $\sum_{q>N}q^{-2}\ll1/(N\log N)$ by Chebyshev's estimate.

For $1\le s\le3$ the \emph{action at $p$} is the linear-fractional map $T_{p,s}(z):=z/D$, $D:=1+(1-z)\psi_s(p)$. For $|z|\le1$ we have $\Re D\ge1$, hence $|T_{p,s}(z)|\le|z|$. For a quasi-character layer at $B$ we put $\tau_{B,p}(s):=T_{p,s}(-v_B(p))$ for $p\nmid B$ and $\tau_B^j(s):=\prod_{p\mid j}\tau_{B,p}(s)$ for squarefree $j$ with $(j,B)=1$; thus $|\tau_{B,p}(s)|\le1$. For $1<s\le3$ we define the absolutely convergent products
\[
\Ee_2(s):=\prod_p\bigl(1+2\psi_s(p)\bigr),\qquad \Ee_B(s):=\prod_{p\nmid B}\bigl(1+(1+v_B(p))\psi_s(p)\bigr),
\]
the last one for a quasi-character layer at $B$; every factor of $\Ee_B(s)$ has real part at least $1$. Since $E_p\psi_s(p)=\varpi_s(p)$ and $E_p=1-\varpi_s(p)$, we have $E_p(s)\bigl(1+(1+v)\psi_s(p)\bigr)=1+v\varpi_s(p)$ for every $v$, and therefore
\begin{equation}\label{eq:s4-local}
\begin{gathered}
P(s)\,\Ee_B(s)=\prod_{p\mid B}E_p(s)\prod_{p\nmid B}\bigl(1+v_B(p)\varpi_s(p)\bigr),\\
\tau_{B,p}(s)\bigl(1+v_B(p)\varpi_s(p)\bigr)=-v_B(p)\,E_p(s)\qquad(p\nmid B).
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:scales}
For $1<s\le2$ one has $\Ee_2(s)\ll(s-1)^{-2}$.
\end{lemma}

\begin{proof}
Since $\log(1+x)\le x$ for $x\ge0$, $\psi_s(p)=p^{-s}+O(p^{-2})$ and $\sum_pp^{-s}=\log\zeta(s)+O(1)=\log(1/(s-1))+O(1)$, we have $\log\Ee_2(s)\le2\sum_p\psi_s(p)\le2\log(1/(s-1))+O(1)$.
\end{proof}

\subsection{The vertex formula and the cube identity}\label{sec:s4-vertex}

\begin{proposition}[Vertex formula]\label{prop:layer-vertex}
Let $K$ be a face functional, let $k$ be squarefree and $1<s\le3$. Then the Dirichlet series $D_k$ of \eqref{eq:Dk} satisfies $D_k(s)=P_k(s)\,\Wh_k(s)$ with
\[
\Wh_k(s)=1+\sum_{B\in\mathfrak P}G_B(k;s)\,\rho^{(B)}_{k_B}(s),
\]
where, for squarefree $j$ with $(j,B)=1$,
\[
\rho^{(B)}_j(s):=\sumb_{(n,B)=1}A_B(n)\prod_{p\mid n}w_{j,s}(p),\qquad A_B(n):=\sum_{d\mid n}y_B(d),\qquad w_{j,s}(p):=\begin{cases}-1,&p\mid j,\\ \psi_s(p),&p\nmid j.\end{cases}
\]
All series converge absolutely, and $|\rho^{(B)}_j(s)|\le3^{\omega(j)}\,\Ee_2(s)$. If the layer at $B$ is a quasi-character layer, then $\rho^{(B)}_j(s)=\Re\bigl(\theta_B\eta_B\,\Ee_B(s)\,\tau_B^j(s)\bigr)$. If $\Lo(K)\le1$, then $\Wh_k(s)\ge0$ for every squarefree $k$ and every $s\in(1,2)$.
\end{proposition}

\begin{proof}
Since $k$ is squarefree and $Y(k)=\mu(k)$, the identity \eqref{eq:Dk} reads
\[
D_k(s)=\mu(k)\sum_MY(kM)\,\vartheta_s(M)M^{-s},
\]
and the series converges absolutely, because $|Y|\le1$ and $0\le\vartheta_s(M)\le1$ for $s\le3$; we may therefore group its terms freely. The function $M\mapsto\vartheta_s(M)M^{-s}$ is multiplicative, with the value $p^{-bs}(1-p^{s-3})$ at $p^b$, $b\ge1$; on squarefree $m$ it is $\varpi_s(m)$. Write $kM=Bd$ as in Section~\ref{sec:s4-types}. If $B=1$, then $M$ is squarefree, $(M,k)=1$ and $\mu(k)Y(kM)=\mu(M)$; these terms contribute
\[
\sumb_{(M,k)=1}\mu(M)\varpi_s(M)=\prod_{p\nmid k}\bigl(1-\varpi_s(p)\bigr)=P_k(s).
\]
Let $B>1$. The primes of $k$ that do not divide $B$ divide $d$, so $k_B\mid d$ and $M=(B/(k,B))\,m$ with $m:=d/k_B$ squarefree and $(m,kB)=1$; conversely, every such $m$ occurs exactly once. The exponent of a prime $p\mid B$ in $M$ is $a_p$ if $p\nmid k$ and $a_p-1\ge1$ if $p\mid k$, so that $\vartheta_s(M)M^{-s}=\gamma_B(k;s)\,\varpi_s(m)$ with $\gamma_B(k;s):=\prod_{p\mid B,\,p\nmid k}E_p\,g_p^{(a_p)}\prod_{p\mid B,\,p\mid k}h_p^{(a_p)}$. Consequently
\begin{equation}\label{eq:apC-split}
D_k(s)=P_k(s)+\mu(k)\sum_{B\in\mathfrak P}\gamma_B(k;s)\,V_{B,k_B}(s),\qquad V_{B,j}(s):=\sumb_{(m,jB)=1}y_B(jm)\,\varpi_s(m).
\end{equation}

The main step is the identity
\begin{equation}\label{eq:apC-alpha}
\mu(j)\,V_{B,j}(s)=P_{j\rad B}(s)\,\rho^{(B)}_j(s)\qquad(j\text{ squarefree},\ (j,B)=1),
\end{equation}
which uses only that $y_B$ is a function on the squarefree numbers prime to $B$. Since $A_B=y_B*1$, we have $y_B(d)=\sum_{e\mid d}\mu(d/e)A_B(e)$. For $d=jm$ with $(j,m)=1$ we write $e=e_1e_2$ with $e_1\mid j$ and $e_2\mid m$; then $\mu(d/e)=\mu(j)\mu(e_1)\mu(m/e_2)$. Putting $m=e_2m'$ and using $\varpi_s(m)=\varpi_s(e_2)\varpi_s(m')$, we obtain
\[
\mu(j)V_{B,j}(s)=\sum_{e_1\mid j}\mu(e_1)\sumb_{(e_2,jB)=1}A_B(e_1e_2)\,\varpi_s(e_2)\sumb_{(m',jBe_2)=1}\mu(m')\varpi_s(m').
\]
The rearrangement is justified because $|A_B(n)|\le2^{\omega(n)}$, by $|y_B|\le1$, and $0\le\varpi_s(n)\le n^{-s}$, so that the triple series is dominated by $3^{\omega(j)}\prod_p(1+2p^{-s})(1+p^{-s})<\infty$. The innermost sum equals $P_{j\rad B}(s)/\prod_{p\mid e_2}E_p(s)$, and $\varpi_s(e_2)/\prod_{p\mid e_2}E_p(s)=\prod_{p\mid e_2}\psi_s(p)$. Every squarefree $n$ prime to $B$ factors uniquely as $n=e_1e_2$ with $e_1=(n,j)$, and then $\prod_{p\mid n}w_{j,s}(p)=\mu(e_1)\prod_{p\mid e_2}\psi_s(p)$. This proves \eqref{eq:apC-alpha}. In the same way
\[
|\rho^{(B)}_j(s)|\le\sumb_{(n,B)=1}2^{\omega(n)}\prod_{p\mid n}|w_{j,s}(p)|=3^{\omega(j)}\prod_{p\nmid jB}\bigl(1+2\psi_s(p)\bigr)\le3^{\omega(j)}\,\Ee_2(s).
\]

We insert \eqref{eq:apC-alpha} with $j=k_B$ into \eqref{eq:apC-split}. Here $\mu(k)=(-1)^{\omega((k,B))}\mu(k_B)$ and $P_{k_B\rad B}=P_k/\prod_{p\mid B,\,p\nmid k}E_p$, so the term of $B$ equals $P_k\,G_B(k;s)\,\rho^{(B)}_{k_B}$. Hence $D_k=P_k\Wh_k$, and the series over $B$ converges absolutely by \eqref{eq:n4-majorant} and the bound for $\rho^{(B)}_j$.

Now let the layer at $B$ be a quasi-character layer. Since $v_B$ is multiplicative, $A_B(n)=\theta_B\Re\bigl(\eta_B\prod_{p\mid n}(1+v_B(p))\bigr)$, and summing over $n$ gives the absolutely convergent Euler product
\[
\rho^{(B)}_j(s)=\theta_B\Re\Bigl(\eta_B\prod_{p\mid j}\bigl(-v_B(p)\bigr)\prod_{p\nmid jB}\bigl(1+(1+v_B(p))\psi_s(p)\bigr)\Bigr).
\]
Multiplying and dividing by the non-zero factors $1+(1+v_B(p))\psi_s(p)$ with $p\mid j$, and using $-v/(1+(1+v)\psi_s(p))=T_{p,s}(-v)$, we obtain $\rho^{(B)}_j(s)=\Re\bigl(\theta_B\eta_B\Ee_B(s)\tau_B^j(s)\bigr)$.

Finally, if $\Lo(K)\le1$, then $D_k(s)\ge0$ for $s\in(1,2)$ by Lemma~\ref{lem:positivity}, and $P_k(s)>0$, since every $E_p(s)$ is positive and $\sum_p|1-E_p(s)|<\infty$. Hence $\Wh_k(s)\ge0$, which completes the proof.
\end{proof}

For a finite set $S$ of primes we put $Q_S:=\prod_{p\in S}p$ and $c^J(s):=\prod_{p\in J}c_p(s)$ for $J\subseteq S$. For powerful $B$ and squarefree $j$ with $B$, $j$ and $Q_S$ pairwise coprime let $V_B(S;j;s):=\sum_{J\subseteq S}c^J(s)\,\rho^{(B)}_{Jj}(s)$. The next identity combines the values of $\Wh$ at the $2^{|S|}$ vertices $Jm$ of a cube; every layer whose powerful part has a prime factor in $S$ drops out of it.

\begin{lemma}[Cube identity]\label{lem:FB}
Let $K$ be a face functional, let $1<s\le3$, let $S$ be a finite set of primes and $m$ squarefree with $(m,Q_S)=1$. Then
\[
\sum_{J\subseteq S}c^J(s)\bigl(\Wh_{Jm}(s)-1\bigr)=\sum_{B\in\mathfrak P,\ (B,Q_S)=1}G_B(m;s)\,V_B(S;m_B;s),
\]
and the series on the right converges absolutely.
\end{lemma}

\begin{proof}
We insert Proposition~\ref{prop:layer-vertex}; for each of the finitely many $J$ the series over $B$ converges absolutely, so we may interchange it with the sum over $J$ and collect the contribution of each layer. If $(B,Q_S)=1$, then $(Jm,B)=(m,B)$, hence $G_B(Jm;s)=G_B(m;s)$ and $(Jm)_B=Jm_B$, and the layer contributes $G_B(m;s)V_B(S;m_B;s)$. Otherwise fix a prime $p\in S$ with $p\mid B$, with exponent $a$, and group the subsets of $S$ in pairs $J'$, $J'\cup\{p\}$ with $p\notin J'$. Passing from $J'$ to $J'\cup\{p\}$ changes neither the index $(J'm)_B$ nor the factors of $G_B$ at the other primes of $B$, and replaces the factor $g_p^{(a)}$ by $-h_p^{(a)}$. The pair therefore contributes a multiple of
\[
c^{J'}\bigl(g_p^{(a)}-c_p\,h_p^{(a)}\bigr)=c^{J'}g_p^{(a)}\,(1-c_p\varkappa_p)=0,
\]
which proves the lemma.
\end{proof}

\subsection{Cube sums and the vanishing of the vertex series at \texorpdfstring{$s=1$}{s=1}}\label{sec:apC-cube}

For $1<s<2$ we put
\[
N(s):=\bigl\lceil(s-1)^{-2}\bigr\rceil,\qquad \eps(s):=(s-1)\log\frac1{s-1}.
\]
Let $S_N$ be the set of odd primes $\le N$. Lemma~\ref{lem:FB} with $S=S_N$ and $m=1$ expresses the sum over the full cube through the layers all of whose primes exceed $N$:
\begin{equation}\label{eq:n4-full}
\sum_{J\subseteq S_N}c^J(s)\bigl(\Wh_J(s)-1\bigr)=\far(s):=\sum_{B\in\mathfrak P,\ (B,Q_{S_N})=1}G_B(1;s)\,V_B(S_N;1;s).
\end{equation}

\begin{lemma}[Cube formula]\label{lem:apC-upper}
Let $K$ be a face functional and $1<s\le2$. Let $S$ be a finite set of primes, and let $B$ be powerful and $j$ squarefree, with $B$, $j$, $Q_S$ pairwise coprime. Then
\begin{equation}\label{eq:apC-cube}
V_B(S;j;s)=\prod_{p\in S}\bigl(1+c_p(s)\bigr)\sumb_{(n,B)=1}A_B(n)\prod_{p\mid n}u_p,\qquad u_p:=\begin{cases}-p^{-3}/(1+p^{-3}),&p\in S,\\-1,&p\mid j,\\ \psi_s(p),&\text{otherwise},\end{cases}
\end{equation}
and $|V_B(S;j;s)|\le3^{\omega(j)}\prod_{p\in S}(1+c_p(s))\cdot\Ee_2(s)$. Consequently $|\far(s)|\ll\Ee_2(s)/N$ for $N\ge3$, with an absolute implied constant.
\end{lemma}

\begin{proof}
We insert the definition of $\rho^{(B)}_{Jj}$ and interchange the finite sum over $J$ with the sum over $n$:
\[
V_B(S;j;s)=\sumb_{(n,B)=1}A_B(n)\sum_{J\subseteq S}c^J(s)\prod_{p\mid n}w_{Jj,s}(p).
\]
The inner sum factors over the primes of $S$. A prime $p\in S$ with $p\nmid n$ contributes the factor $1+c_p$. A prime $p\in S$ with $p\mid n$ contributes $\psi_s(p)$ if $p\notin J$ and $-c_p$ if $p\in J$, hence the factor $\psi_s(p)-c_p(s)=-p^{-3}/E_p(s)$. The primes $p\mid n$ outside $S$ contribute $w_{j,s}(p)$. Since $(1+c_p(s))E_p(s)=1+p^{-3}$, this gives \eqref{eq:apC-cube}. For $s\le2$ we have $\varpi_s(p)\ge p^{-2}-p^{-3}\ge2p^{-3}$ and $E_p(s)\le1+p^{-3}$, hence $|u_p|\le\psi_s(p)$ for $p\in S$. Using $|A_B(n)|\le2^{\omega(n)}$ we bound the sum over $n$ by $3^{\omega(j)}\prod_{p\nmid jB}(1+2\psi_s(p))\le3^{\omega(j)}\Ee_2(s)$, which is the bound for $V_B$. For $S=S_N$ and $j=1$ it gives, with \eqref{eq:s4-mertens}, $|V_B(S_N;1;s)|\ll\Ee_2(s)\log N$. The powerful numbers $B$ in $\far(s)$ have all their prime factors greater than $N$, so the second bound in \eqref{eq:n4-majorant} with $k=1$ gives $|\far(s)|\ll\Ee_2(s)/N$.
\end{proof}

\begin{lemma}[Cube sums]\label{lem:apC-lower}
Let $K$ be a face functional with $\Lo(K)\le1$, let $1<s<2$ and $N\ge3$. Then, for every family $\mathcal J$ of subsets of $S_N$,
\[
0\le\sum_{J\in\mathcal J}c^J(s)\,\Wh_J(s)\le\prod_{p\le N}\bigl(1+c_p(s)\bigr)+\far(s).
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:layer-vertex}, $\Wh_J(s)\ge0$ for every $J$, so the sum over $\mathcal J$ is non-negative and at most the sum over all $J\subseteq S_N$, which equals $\sum_{J\subseteq S_N}c^J+\far(s)$ by \eqref{eq:n4-full}.
\end{proof}

The hypothesis $\Lo(K)\le1$ enters this section only through Lemma~\ref{lem:apC-lower}. For squarefree $k$ let $R_k:=D_k-P_k$ be the \emph{correction series} at $k$. The first step of the proof of Proposition~\ref{prop:layer-vertex}, which is valid for complex $s$ with $\sigma=\Re s>1$ because $\sum_M|\vartheta_s(M)M^{-s}|\le\prod_p\bigl(1+\sum_{b\ge1}(p^{-b\sigma}+p^{-3-(b-1)\sigma})\bigr)<\infty$, gives $R_k(s)=\mu(k)\sum_MY(kM)\vartheta_s(M)M^{-s}$, the sum over the $M$ with $kM$ not squarefree; this series converges absolutely, and $R_k$ is holomorphic in $\Re s>1$.

\begin{lemma}[Vanishing at $s=1$]\label{lem:slopes}
Let $K$ be a face functional with $\Lo(K)\le1$, let $k$ be squarefree, and let $s\in(1,\frac43]$ be such that $N(s)$ is not less than the prime factors of $k$. Then
\[
0\le\Wh_k(s)\le C\,k^{4/3}\log\frac2{s-1},\qquad 0\le D_k(s)\le C_k\,\eps(s),
\]
where $C$ is an absolute constant and $C_k$ depends only on $k$. In particular $D_k(s)\to0$ and $R_k(s)\to0$ as $s\downarrow1$.
\end{lemma}

\begin{proof}
The vertex $k$ is one of the vertices of the full cube on the primes up to $N=N(s)\ge9$, and all vertices contribute non-negatively. By Lemmas~\ref{lem:apC-upper} and~\ref{lem:scales}, $|\far(s)|\ll\Ee_2(s)/N\ll(s-1)^{-2}/N\le1$. The set of prime factors of $k$ is a subset of $S_N$, and Lemma~\ref{lem:apC-lower} with $\mathcal J=\{k\}$ and \eqref{eq:s4-mertens} give $0\le c^k(s)\Wh_k(s)\ll\log N\ll\log(2/(s-1))$, since $N\le2(s-1)^{-2}$. As $E_p(s)\le1$, we have $c^k(s)=k^{-s}/\prod_{p\mid k}E_p(s)\ge k^{-s}\ge k^{-4/3}$, which gives the bound for $\Wh_k$. Finally, by \eqref{eq:s3-P}, $P$ is holomorphic near $[1,\frac43]$ with a zero at $1$, so $0<P_k(s)=P(s)/\prod_{p\mid k}E_p(s)\ll(\frac32)^{\omega(k)}(s-1)$; with $D_k=P_k\Wh_k$ and $\log(2/(s-1))\le2\log(1/(s-1))$ this gives the bound for $D_k$, and $R_k=D_k-P_k\to0$.
\end{proof}

\begin{corollary}\label{cor:slopes}
Let $K$ be a face functional with $\Lo(K)\le1$ and $k$ squarefree. If $R_k$, restricted to real $s>1$, extends continuously to $s=1$, then $R_k(1)=0$.
\end{corollary}

\section{Positivity at every vertex}\label{sec:vertex-landau}

The previous section supplied the zero at $s=1$. It is essential here:
without it, the Gamma factor in the Mellin transform would leave a real pole
that prevents Landau's argument from crossing that point.
We now prove Theorem~\ref{thm:s1-vertex}(b). Holomorphic continuation of the
correction series along the specified real segment forces absolute convergence
of the positive-profile transform in the larger strip. Positivity belongs to
the folded integral, not to $D_k$ with the same sign on both sides of $1$:
the Gamma factor changes sign, so $\mathcal D_k<0$ to the left and
$\mathcal D_k>0$ to the right. The resulting holomorphic total series must
cancel exactly the poles of its Euler part. Proposition~\ref{prop:ydensity}
uses this at vertex $1$; Section~\ref{sec:s7-continuation} needs it at every
vertex.

We keep the notation of Sections~\ref{sec:G} and~\ref{sec:layers}. By \eqref{eq:s3-P}, $P$ is meromorphic in $\Re s>0$, its poles are the zeros of $\zeta(s)$, with the same multiplicities, and it has a simple zero at $s=1$; for squarefree $k$ the same holds for $P_k=P/\prod_{p\mid k}E_p$, because the functions $E_p$ are holomorphic and zero-free in $\Re s>0$. For real $s\in(0,1)$ we have $\zeta(s)<0$, $1-2^{-s}>0$, $H_0(s)>0$ and $E_p(s)>0$, hence $P_k(s)<0$, whereas $P_k(s)>0$ for $s>1$; and since $(s-1)\zeta(s)\to1$, we have $P_k'(1)=2H_0(1)/\prod_{p\mid k}E_p(1)>0$. Recall that $R_k=D_k-P_k$ is holomorphic in $\Re s>1$, and put $f_k:=\prod_{p\mid k}E_p\cdot R_k$, so that $f_1=R_1$ and $\Wh_k=D_k/P_k=1+f_k/P$.

\begin{theorem}[Landau's theorem at every vertex]\label{thm:vertex-landau}
Let $K$ be a face functional with $\Lo(K)\le1$, let $k$ be squarefree, $0<\sigma_1<1$ and $\mathcal S:=\{\sigma_1<\Re s<2\}$. Suppose that there are a continuous function $r>0$ on $(\sigma_1,2)$ and a holomorphic function on $U:=\{\sigma+it:\ \sigma_1<\sigma<2,\ |t|<r(\sigma)\}$ that coincides with $R_k$ on $U\cap\{\Re s>1\}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The integral $\int_0^\infty F_k(x)x^{s-3}\,dx$ converges absolutely for $s\in\mathcal S$, and
\[
\mathcal D_k(s):=\frac1{\Gamma(s-2)\sin(\pi(s-2)/2)}\int_0^\infty F_k(x)\,x^{s-3}\,dx
\]
is holomorphic on $\mathcal S$ and equals $D_k(s)$ for $1<\Re s<2$.
\item The function $F^{(k)}:=\prod_{p\mid k}E_p\cdot\mathcal D_k-P$ is meromorphic on $\mathcal S$ and equals $f_k$ for $1<\Re s<2$, and $F^{(k)}+P$ is holomorphic on $\mathcal S$. Thus the poles of $F^{(k)}$ are exactly the zeros of $\zeta(s)$ in $\mathcal S$, with the same multiplicities.
\item For real $s\in(\sigma_1,1)$ one has $\mathcal D_k(s)<0$; moreover $\mathcal D_k(1)=0$ and $\mathcal D_k'(1)>0$. Hence $\mathcal D_k/P_k$, which continues $\Wh_k$ holomorphically to a neighbourhood of the real segment $(\sigma_1,2)$, is strictly positive on this segment. The zero of $\mathcal D_k$ at $1$ is simple.
\item If the hypothesis also holds for the vertex $1$, then $F^{(k)}-F^{(1)}=\prod_{p\mid k}E_p\cdot\mathcal D_k-\mathcal D_1$ is holomorphic on $\mathcal S$.
\end{enumerate}
\end{theorem}

In the proof, Landau's theorem pushes the abscissa of convergence of the Mellin transform of the non-negative profile $F_k$ to the left; the only obstruction, the pole of $\Gamma(w)$ at $w=-1$, is removed by Lemma~\ref{lem:slopes}, and folding the absolutely convergent integral onto $(0,\pi)$ gives the signs in (iii).

\begin{proof}
\emph{Step 1: the point $s=1$.} We denote the continuation again by $R_k$. Since $\zeta(\sigma)\ne0$ for real $\sigma\in(0,1)\cup(1,\infty)$, as in the proof of Theorem~\ref{thm:G}, and the zeros of $\zeta$ are discrete, there is a continuous function $r'$ on $(\sigma_1,2)$ with $0<r'\le r$ such that $U':=\{\sigma+it:\ \sigma_1<\sigma<2,\ |t|<r'(\sigma)\}$ contains no zero of $\zeta$. Then $P_k$ is holomorphic on $U'$, and $D_{U'}:=P_k+R_k$ is holomorphic on $U'$ and coincides with $D_k$ on $U'\cap\{\Re s>1\}$. The continuation $R_k$ is continuous at $s=1$, so $R_k(1)=0$ by Corollary~\ref{cor:slopes}; as $P_k(1)=0$, we get $D_{U'}(1)=0$. Every vertical line meets $U'$ in an interval symmetric about the real axis, so $U'$ and its intersections with half-planes $\{\Re s>c\}$ are connected.

\emph{Step 2: Landau's theorem.} By Lemma~\ref{lem:positivity}, $F_k$ is bounded, $F_k(x)=O(x\log(2/x))$ as $x\to0^+$, $F_k\ge0$ on $(0,\pi)$, and $\int_0^\infty F_k(x)x^{w-1}\,dx=\Gamma(w)\sin(\pi w/2)\,D_k(2+w)$ for $-1<\Re w<0$. Fix $x_0\in(0,\pi)$ and split this integral as $J_0(w)+J_\infty(w)$ into the integrals over $(0,x_0)$ and $(x_0,\infty)$. Since $F_k$ is bounded, $J_\infty$ converges absolutely and is holomorphic in $\Re w<0$. The substitution $x=x_0/u$ gives $J_0(w)=x_0^w\Psi(1+w)$ with $\Psi(z):=\int_1^\infty F_k(x_0/u)u^{-z}\,du$, where $u\mapsto F_k(x_0/u)$ is continuous, bounded and non-negative; its abscissa of convergence $\sigma_c$ satisfies $\sigma_c\le0$. Let $V:=\{z:\ \Re z<1,\ z+1\in U'\}$. The function
\[
z\longmapsto x_0^{1-z}\Bigl(\Gamma(z-1)\sin\frac{\pi(z-1)}2\,D_{U'}(z+1)-J_\infty(z-1)\Bigr)
\]
is holomorphic on $V$: in $-2<\Re w<0$ the function $\Gamma(w)\sin(\pi w/2)$ is holomorphic and zero-free except for a simple pole at $w=-1$, and this pole is cancelled by the zero of $D_{U'}$ at $1$ supplied by Step~1. It coincides with $\Psi$ on $V\cap\{0<\Re z<1\}$, hence on the connected set $V\cap\{\Re z>\sigma_c\}$. If $\sigma_c>\sigma_1-1$, then $\sigma_c\in V$, and this function would continue $\Psi$ analytically to a neighbourhood of $\sigma_c$, contrary to the positive-abscissa Lemma~\ref{lem:positive-abscissa} (the integral form of Landau's theorem \cite[Lemma~15.1]{MV}). Hence $\sigma_c\le\sigma_1-1$. As the integrand of $\Psi$ is non-negative, $\Psi(z)$ converges absolutely for $\Re z>\sigma_1-1$; so $\int_0^\infty|F_k(x)|x^{\Re w-1}\,dx<\infty$ for $\sigma_1-2<\Re w<0$, and $\int_0^\infty F_k(x)x^{w-1}\,dx$ is holomorphic in this strip. Since $1/\Gamma$ is entire and $\sin(\pi w/2)\ne0$ for $-2<\Re w<0$, the function $\mathcal D_k$ is holomorphic on $\mathcal S$, and $\mathcal D_k=D_k$ for $1<\Re s<2$. This proves (i).

\emph{Step 3: the poles.} The function $\prod_{p\mid k}E_p\cdot\mathcal D_k$ is holomorphic on $\mathcal S$, and for $1<\Re s<2$ it equals $\prod_{p\mid k}E_p\cdot(P_k+R_k)=P+f_k$. With the properties of $P$ recalled above this gives (ii), and (iv) follows from (i) for the vertices $k$ and $1$.

\emph{Step 4: the signs.} Let $w\in(\sigma_1-2,0)$ be real. By (i) the integral $\int_0^\infty F_k(x)x^{w-1}\,dx$ converges absolutely, and this is all that the folding of the integral onto $(0,\pi)$ requires (Remark~\ref{rem:apA-folding}). Hence
\[
\Gamma(w)\sin\frac{\pi w}2\,\mathcal D_k(2+w)=\int_0^\pi F_k(x)K_w(x)\,dx,\qquad K_w(x)=\sum_{m\ge0}(-1)^m(x+m\pi)^{w-1},
\]
for real $w\in(\sigma_1-2,0)$, $w\ne-1$, the left-hand side being $\int_0^\infty F_k(x)x^{w-1}\,dx$ by the definition of $\mathcal D_k$. Since $K_w>0$, the right-hand side is strictly positive: $F_k\ge0$ and has mass $2$ by Lemma~\ref{lem:profile-mass}. For $-2<w<-1$ we have $\Gamma(w)=\Gamma(w+2)/(w(w+1))>0$ and $\sin(\pi w/2)<0$; hence $\mathcal D_k(s)<0$ for $s\in(\sigma_1,1)$, which is the main new assertion. By the identity theorem $\mathcal D_k=D_{U'}$ on $U'$, so $\mathcal D_k(1)=0$. As $w\to-1$ we have $\Gamma(w)\sin(\pi w/2)=(w+1)^{-1}+O(1)$, the residue of $\Gamma$ at $-1$ being $-1$; so the left-hand side tends to $\mathcal D_k'(1)$, and the right-hand side stays non-negative and is continuous in $w$. Hence $\mathcal D_k'(1)>0$, since its limiting integral has positive kernel and nonzero profile. Finally, $\mathcal D_k/P_k$ is holomorphic near the segment $(\sigma_1,2)$, the simple zero of $P_k$ at $1$ being cancelled by that of $\mathcal D_k$. It is strictly positive on $(\sigma_1,1)$, where $\mathcal D_k<0$ and $P_k<0$; on $(1,2)$ by the same positive folded integral and $P_k>0$; and at $s=1$, where its value is $\mathcal D_k'(1)/P_k'(1)>0$. This proves (iii).
\end{proof}

Since $\mathcal D_k/P_k=1+F^{(k)}/P$ and $P<0$ on $(\sigma_1,1)$, part (iii) says that $F^{(k)}(s)<|P(s)|$ for real $s\in(\sigma_1,1)$, a necessary condition for $\Lo(K)\le1$ that is not contained in Lemma~\ref{lem:positivity}.

At this point the continuation argument has already identified the poles
needed below. Normalization of the positive profile also gives quantitative
information: Appendix~\ref{app:contact-quantitative} proves a strict Mellin
lower bound and, under the same continuation hypothesis,
$\mathcal D_k'(1)>C_1(M)>99/100$. These estimates refine the contact but are
not required for the following transfer principle or the invariance argument.

\begin{corollary}[Transfer principle]\label{cor:transfer}
Let $K$ be a face functional with $\Lo(K)\le1$, and suppose that the hypothesis of Theorem~\ref{thm:vertex-landau} holds for $k=1$. Then $\zeta(s)\ne0$ for $\Re s>\sigma_1$ if and only if the continuation $F^{(1)}$ of $R_1=D_1-P$ is holomorphic on $\mathcal S$.
\end{corollary}

\begin{proof}
Since $\zeta(s)\ne0$ for $\Re s\ge1$, the zeros of $\zeta$ with $\Re s>\sigma_1$ lie in $\mathcal S$, and by Theorem~\ref{thm:vertex-landau}(ii) they are exactly the poles of $F^{(1)}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ydensity}]
Let $\max(\sigma_y(K),0)<\sigma_1<1$. Since $|\vartheta_s(M)|\le\tau(M)$ for $\Re s\le3$, the series $R_1(s)=\sum_{M\in\NS}Y(M)\vartheta_s(M)M^{-s}$ is dominated by $\sum_{n\in\NS}|Y(n)|\tau(n)n^{-\sigma_1}<\infty$ for $\sigma_1\le\Re s\le2$, so it defines a holomorphic function on $\mathcal S$. Thus the hypothesis of Theorem~\ref{thm:vertex-landau} holds for $k=1$, and $F^{(1)}$, which coincides with this function for $1<\Re s<2$, is holomorphic on $\mathcal S$. By Corollary~\ref{cor:transfer}, $\zeta(s)\ne0$ for $\Re s>\sigma_1$, and $\sigma_1$ is arbitrary.
\end{proof}

\section{Continuable corrections and zeros of \texorpdfstring{$\zeta(s)$}{zeta(s)}}\label{sec:s7-continuation}

In this section the density conditions of Section~\ref{sec:G} are replaced by an analytic continuation, and we prove Theorem~\ref{thm:continuable}. The central statement is the invariance principle (Theorem~\ref{thm:invariance}): at a zero of $\zeta(s)$ only the classes of components with principal exponent $-1$ can carry the pole of the continued correction series. The input is Theorem~\ref{thm:vertex-landau} at every vertex.

\subsection{Components, base types and the continuation}\label{sec:n7-components}

We keep the notation of Sections~\ref{sec:layers} and~\ref{sec:vertex-landau}; in particular $f_k=\prod_{p\mid k}E_p\cdot R_k$. Let $K$ have corrections of $\ell^1$-rank, so that every layer is of the form $y_B(d)=\sum_i\theta_{B,i}\Re(\eta_{B,i}v_{B,i}(d))$ as in Section~\ref{sec:intro}, with $\Theta:=\sup_B\sum_i|\theta_{B,i}|<\infty$. A pair $b=(B,i)$ is a \emph{component}, with data $\theta_b,\eta_b,v_b$ and powerful part $B$; sums over $b$ run over all components. Quasi-character layers with bounded $\theta_B$ are the case of one component for each layer. If $v_b$ is real-valued, we normalise $\eta_b=1$, as in Definition~\ref{def:s4-layer}.

For $\sigma=\Re s\ge\frac12$ we have $|\varpi_s(p)|\le3^{-1/2}+3^{-3}<0.62$, so that $|1+z\varpi_s(p)|>0.38$ for $|z|\le1$. For a component $b$ and $\frac12\le\sigma\le2$ we put
\begin{gather*}
\gamma_B(s):=\prod_{p\mid B}p^{-a_ps}\bigl(1-p^{s-3}\bigr),\qquad \tau_{b,p}(s):=\frac{-v_b(p)E_p(s)}{1+v_b(p)\varpi_s(p)}\quad(p\nmid B),\\
\kappa_b(k;s):=\prod_{p\mid k,\ p\mid B}\bigl(-\varkappa_p(s)\bigr)\prod_{p\mid k,\ p\nmid B}\tau_{b,p}(s)
\end{gather*}
for squarefree $k$, and $\Lambda_b(s):=\prod_{p\nmid B}(1+v_b(p)\varpi_s(p))$ for $\sigma>1$; the same expressions with $\overline{v_b}$ in place of $v_b$ are marked by a star. For real $s$, $\tau_{b,p}(s)=T_{p,s}(-v_b(p))$ by \eqref{eq:s4-local}. The function $\kappa_b$ is multiplicative in $k$, and
\begin{equation}\label{eq:n7-bounds}
\begin{gathered}
|\gamma_B(s)|\le\prod_{p\mid B}2p^{-a_p\sigma},\qquad|\tau_{b,p}(s)|<4.3,\qquad|\varkappa_p(s)|\le2p^{\sigma},\\
\bigl|\tau_{b,p}(s)+v_b(p)\bigr|=\Bigl|\frac{v_b(p)(1+v_b(p))\varpi_s(p)}{1+v_b(p)\varpi_s(p)}\Bigr|\le11p^{-\sigma}.
\end{gathered}
\end{equation}
Since $\sum_B\prod_{p\mid B}Cp^{-a_p\sigma}=\prod_p(1+C\sum_{a\ge2}p^{-a\sigma})-1<\infty$ for every $C$ and $\sigma>\frac12$, sums of $|\theta_b\gamma_B|$ over the components converge, uniformly for $\sigma\ge\sigma'>\frac12$.

\begin{lemma}[Component formula]\label{lem:n7-components}
Let $K$ be a face functional with corrections of $\ell^1$-rank and $k$ squarefree. For $1<\Re s<2$,
\begin{equation}\label{eq:s7-R1}
f_k(s)=\frac12\sum_b\theta_b\gamma_B(s)\bigl(\eta_b\Lambda_b(s)\kappa_b(k;s)+\overline{\eta_b}\,\Lambda^*_b(s)\kappa^*_b(k;s)\bigr),
\end{equation}
and the series converges absolutely and locally uniformly.
\end{lemma}

\begin{proof}
Let $s$ be real. By Proposition~\ref{prop:layer-vertex}, $f_k=P(\Wh_k-1)=P\sum_BG_B(k;s)\rho^{(B)}_{k_B}$. The function $A_B$ is linear in $y_B$, and $|\sum_i\theta_{B,i}\Re(\eta_{B,i}\prod_{p\mid n}(1+v_{B,i}(p)))|\le\Theta2^{\omega(n)}$; so the formula of that proposition for quasi-character layers applies to each component, and $\rho^{(B)}_j=\sum_i\Re(\theta_b\eta_b\Ee_b\tau_b^j)$, where $\Ee_b$ and $\tau_b^j$ are formed with $v_b$. By \eqref{eq:s4-local}, $P\Ee_b=\prod_{p\mid B}E_p\cdot\Lambda_b$, and $G_B(k;s)\prod_{p\mid B}E_p=\gamma_B\prod_{p\mid(k,B)}(-\varkappa_p)$ because $h_p^{(a)}=\varkappa_pg_p^{(a)}$. This gives \eqref{eq:s7-R1} for real $s$, the two terms being complex conjugates. By \eqref{eq:n7-bounds} and $|\Lambda_b(s)|\le\prod_p(1+2p^{-\sigma})$, the series converges absolutely and locally uniformly in $1<\Re s<2$, and both sides are holomorphic there; the identity theorem gives the general case.
\end{proof}

For a Dirichlet character $\chi$ and $\Re s>1$ let $\log L(s,\chi):=\sum_{n\ge2}\Lambda(n)\chi(n)n^{-s}/\log n$ and $L(s,\chi)^a:=\exp(a\log L(s,\chi))$ for $a\in\C$; likewise for $\zeta$.

\begin{definition}\label{def:s7-continuable}
Let $\frac12\le\sigma_0<1$, and let $v^\circ$ be a base type with abscissa $\sigma_0$ and principal exponent $\alpha\in[-1,1]$, that is, \eqref{eq:s7-base} holds for all primes $p$ with the data described there. For $\frac12<\Re s_0<1$ the \emph{weighted order} of $v^\circ$ at $s_0$ is $e_{v^\circ}(s_0):=\alpha\ord_{s=s_0}\zeta(s)+\sum_ja_j\ord_{s=s_0}L(s-iu_j,\chi_j)$. The \emph{exceptional abscissa} $\beta(v^\circ)$ is the largest real $\sigma\in(\frac12,1)$ with $e_{v^\circ}(\sigma)\notin\{0,1,2,\dots\}$, and $\beta(v^\circ):=\frac12$ if there is none. The components of a functional with corrections of $\ell^1$-rank are \emph{uniformly close} to base types $v^\circ_1,\dots,v^\circ_C$ with abscissa $\sigma_0$ if there are a map $b\mapsto c(b)\in\{1,\dots,C\}$ and a constant $B_0$ such that, for every component $b$,
\begin{equation}\label{eq:s7-close}
\sum_{p\nmid B}\bigl|v_b(p)-v^\circ_{c(b)}(p)\bigr|\,p^{-\sigma_0}\le B_0 .
\end{equation}
The components with $c(b)=c$ form the \emph{class} $c$. We put $\beta':=\max(\sigma_0,\beta(v^\circ_c))$, the maximum over the classes that contain a component.
\end{definition}

The functions $L(s,\chi_j)$ are entire and do not vanish for $\Re s\ge1$ \cite[Chs.~9 and~14]{Dav2}, and $\zeta(s)$ has no zeros on the real segment $(0,1)$; so $e_{v^\circ}(\sigma)$ vanishes for all but finitely many real $\sigma\in(\frac12,1)$, it does not involve $\alpha$ there, and $\beta(v^\circ)<1$. For a real non-principal character $\chi$ let $\beta_\chi$ be the largest real zero of $L(s,\chi)$ in $(\frac12,1)$, or $\frac12$ if there is none; then $\beta(\rho\chi)\le\beta_\chi$ for constants $\rho\in(0,1]$, $\beta(\chi)=\frac12$, and $\beta(-\chi)=\beta_\chi$, since the weighted order of $-\chi$ at a real zero of $L(s,\chi)$ is negative.

Let $K$ be a face functional whose components are uniformly close to $v^\circ_1,\dots,v^\circ_C$, with data $\alpha_c,a_{cj},\chi_{cj},u_{cj},w_c$. For $\Re s>1$ put
\[
\mathfrak L_c(s):=\zeta(s)^{\alpha_c}\prod_jL(s-iu_{cj},\chi_{cj})^{a_{cj}},\qquad\mathfrak L^*_c(s):=\zeta(s)^{\alpha_c}\prod_jL(s+iu_{cj},\overline{\chi_{cj}})^{\overline{a_{cj}}} .
\]
We call the pairs $h=(c,\pm)$ \emph{half-classes} and write $\mathfrak L_h$ for $\mathfrak L_c$ or $\mathfrak L^*_c$, $\alpha_h:=\alpha_c$, and $v^\circ_h$ for $v^\circ_c$ or $\overline{v^\circ_c}$; the weighted order of $h=(c,-)$ at $s_0$ is $e_h(s_0):=\overline{e_c(\bar s_0)}$, because $L(s+iu,\bar\chi)=\overline{L(\bar s-iu,\chi)}$. Let $\mathcal Z$ be the set of zeros in $\Re s>\frac12$ of the finitely many functions $L(s\mp iu_{cj},\cdot)$ that occur for the classes containing a component, and $Z_\zeta$ the set of zeros of $\zeta(s)$.

\begin{lemma}[Continuation through $L$-functions]\label{lem:s7-Lcont}
Let $K$ be a face functional with corrections of $\ell^1$-rank whose components are uniformly close to base types $v^\circ_1,\dots,v^\circ_C$ with abscissa $\sigma_0$, and let $k$ be squarefree.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item There are functions $\Psi_{h,k}$, holomorphic in $\Re s>\sigma_0$, such that
\begin{equation}\label{eq:s7-R1L}
f_k=\sum_h\mathfrak L_h\Psi_{h,k}\qquad(1<\Re s<2).
\end{equation}
For $h=(c,+)$ one has $\Psi_{h,k}=\frac12G_c\sum_{c(b)=c}\theta_b\eta_b\gamma_Br_b\,\kappa_b(k;\cdot)$, where $G_c$ is holomorphic and zero-free in $\Re s>\sigma_0$, the $r_b$ are holomorphic there with $|r_b(s)|\le2.64^{\omega(B)}e^{3B_0}$, and the series converges absolutely and uniformly on compact subsets of $\Re s>\sigma_0$; for $h=(c,-)$ the same holds with the starred data.
\item Suppose that all principal exponents lie in $\{-1,0,1\}$ and that $\Lo(K)\le1$. Then $R_k$ satisfies the hypothesis of Theorem~\ref{thm:vertex-landau} with $\sigma_1=\beta'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix $c$, write $v^\circ=v^\circ_c$ with the data of \eqref{eq:s7-base}, and for a component $b$ of the class put $\nu_b:=v_b-v^\circ$. For $\Re s>1$ we have $\Lambda_b=\mathcal L_cr_b$ with
\[
\mathcal L_c(s):=\prod_p\bigl(1+v^\circ(p)\varpi_s(p)\bigr),\qquad r_b(s):=\prod_{p\mid B}\frac1{1+v^\circ(p)\varpi_s(p)}\prod_{p\nmid B}\Bigl(1+\frac{\nu_b(p)\varpi_s(p)}{1+v^\circ(p)\varpi_s(p)}\Bigr).
\]
For $\Re s\ge\sigma_0$ a factor of the second product differs from $1$ by at most $|\nu_b(p)|(p^{-\sigma_0}+p^{-3})/0.38\le3|\nu_b(p)|p^{-\sigma_0}$; by \eqref{eq:s7-close} the product converges uniformly there, $r_b$ is holomorphic in $\Re s>\sigma_0$, and $|r_b|\le0.38^{-\omega(B)}e^{3B_0}$.
The convenient bounds used below follow from
$0.38^{-1}<2.64$ and $2\cdot2.64<5.3<6$; these are
technical upper bounds, not sharp constants. Next, for $\Re s\ge\frac12$ and principal logarithms, $\log(1+v^\circ(p)\varpi_s(p))=v^\circ(p)p^{-s}+O(p^{-2\sigma}+p^{-3})$. For a character $\chi$, principal or not, $u\in\R$ and $\Re s>1$,
\[
\sum_p\chi(p)p^{iu-s}=\log L(s-iu,\chi)-\ell_\chi(s-iu),\qquad\ell_\chi(s):=-\log\bigl(1-\chi(2)2^{-s}\bigr)+\sum_p\sum_{n\ge2}\frac{\chi(p)^np^{-ns}}n,
\]
where $\ell_\chi$ is holomorphic in $\Re s>\frac12$ and its first term accounts for the Euler factor at $2$. Hence $\mathcal L_c=\mathfrak L_cG_c$ with $G_c:=\exp g_c$,
\[
g_c(s):=\sum_p\Bigl(\log\bigl(1+v^\circ(p)\varpi_s(p)\bigr)-v^\circ(p)p^{-s}\Bigr)+\sum_pw(p)p^{-s}-\alpha\,\ell_{\mathrm{tr}}(s)-\sum_ja_j\,\ell_{\chi_j}(s-iu_j),
\]
$\ell_{\mathrm{tr}}$ being $\ell_\chi$ for the trivial character. The first series converges absolutely and locally uniformly in $\Re s>\frac12$, and the second is a Dirichlet series that converges in $\Re s>\sigma_0$; so $G_c$ is holomorphic and zero-free in $\Re s>\sigma_0$. The same holds for the starred products, since $\sum_p\overline{w(p)}p^{-s}$ also converges there. Inserting $\Lambda_b=\mathfrak L_cG_cr_b$ and its starred analogue into \eqref{eq:s7-R1} gives \eqref{eq:s7-R1L}; the series for $\Psi_{h,k}$ converges as stated by \eqref{eq:n7-bounds}, because $\sum_b|\theta_b\gamma_Br_b|\le\Theta e^{3B_0}\sum_B\prod_{p\mid B}5.3p^{-a_p\sigma}$.

(b) Classes without components have $\Psi_{h,k}=0$ and are omitted. The set $\mathcal Z$ is closed and discrete in the strip $\frac12<\Re s<1$. Let $E$ be the finite set of its points on the real segment $(\beta',1)$. By the definition of $\beta'$, the weighted orders $e_c(\sigma_*)$ at $\sigma_*\in E$ lie in $\{0,1,2,\dots\}$, and so do the $e_h(\sigma_*)$, which for real $\sigma_*$ are their complex conjugates. Let $r(\sigma):=\frac12\min(1,\operatorname{dist}(\sigma,(\mathcal Z\setminus E)\cup Z_\zeta))$ for $\beta'<\sigma<2$ and $U:=\{\sigma+it:\ \beta'<\sigma<2,\ |t|<r(\sigma)\}$; this set is simply connected and meets $\mathcal Z\cup Z_\zeta$ only in $E$. The functions $\mathfrak L_h$ continue analytically along every path in $U\setminus(E\cup\{1\})$ that starts in $\Re s>1$. Near $\sigma_*\in E$ every $L$-function involved is a power of $s-\sigma_*$ times a function that does not vanish at $\sigma_*$, so continuation around $\sigma_*$ multiplies $\mathfrak L_h$ by $\exp(2\pi ie_h(\sigma_*))=1$, and $\mathfrak L_h$ is $(s-\sigma_*)^{e_h(\sigma_*)}$ times a function holomorphic near $\sigma_*$. Near $s=1$ the factor $\zeta^{\alpha}$ with $\alpha\in\{-1,0,1\}$ is single-valued, with at most a simple pole. Hence every $\mathfrak L_h$ is a single-valued holomorphic function on $U\setminus\{1\}$ with at most a simple pole at $1$, and by (a) so is the continuation $\sum_h\mathfrak L_h\Psi_{h,k}$ of $f_k$. If it had a pole at $1$, then $|f_k(s)|\to\infty$ as $s\downarrow1$; but $f_k=\prod_{p\mid k}E_p\cdot R_k\to0$ by Lemma~\ref{lem:slopes}. So $f_k$, and with it $R_k$, continues holomorphically to $U$.
\end{proof}

\subsection{The invariance principle}\label{sec:n7-invariance}

Let $K$ be as in Lemma~\ref{lem:s7-Lcont}(b), and put $\mathcal S:=\{\beta'<\Re s<2\}$. By that lemma and Theorem~\ref{thm:vertex-landau}, for every squarefree $k$ the function $f_k$ has a single-valued meromorphic continuation $F^{(k)}$ to $\mathcal S$, and
\begin{equation}\label{eq:n7-FP}
F^{(k)}+P\quad\text{is holomorphic on }\mathcal S .
\end{equation}
Suppose that $\zeta(s)$ has a zero $\rho_0$ of order $m\ge1$ with $\Re\rho_0>\beta'$. Choose a closed disc $\bar D$ with centre $\rho_0$ and radius $r$ in $\{\beta'<\Re s<1\}$ that contains no point of $\mathcal Z\cup Z_\zeta$ other than $\rho_0$, let $s(t):=\rho_0+re^{it}$ for $0\le t\le2\pi$, and let $\gamma$ be a path in $\mathcal S\setminus(\mathcal Z\cup Z_\zeta\cup\{1\})$ from $\frac32$ to $s(0)$, followed by the circle $t\mapsto s(t)$. The logarithms of $\zeta$ and of the $L$-functions, and hence the functions $\mathfrak L_h$, continue analytically along $\gamma$; we write $\mathfrak L_h(s(t))$ for the resulting continuous functions on $[0,2\pi]$, whose values at $t=0$ and $t=2\pi$ may differ. For a continuous function $G$ on $[0,2\pi]$ and $j\ge0$ let
\[
\ell_j(G):=\frac1{2\pi i}\int_0^{2\pi}G(t)\,\bigl(s(t)-\rho_0\bigr)^j\,s'(t)\,dt,
\]
and write $\ell_j(G)$ for $\ell_j(G\circ s)$ if $G$ is a function near the circle. Thus $\ell_j(G)=0$ if $G$ is holomorphic near $\bar D$. We put
\[
\pi_j:=-\ell_j(P),\quad A_{h,j}(k):=\ell_j\bigl(\mathfrak L_h(s(\cdot))\,\Psi_{h,k}\bigr),\quad A^{(\alpha)}_j(k):=\sum_{h:\ \alpha_h=\alpha}A_{h,j}(k)\quad(\alpha\in\{-1,0,1\}).
\]
Since $P$ has a pole of order $m$ at $\rho_0$, we have $\pi_{m-1}\ne0$, and $\pi_j=0$ for $j\ge m$.

Taking a contour integral avoids expanding each component at the possible
pole, but it leaves an infinite sum. We need one bound that controls this
sum, its integral, and its change when a new prime is added. The next lemma
provides that bound before any prime average is taken; componentwise
convergence alone would not justify the argument.
\begin{lemma}[Normal convergence and the exceptional-prime tail]
\label{lem:uniform-polar-tail}
For $b$ in class $c$ write
$g_{b,k}=\tfrac12\theta_b\eta_b\gamma_BG_cr_b\kappa_b(k;\cdot)\mathfrak L_c$,
and use the starred analogue for $g^*_{b,k}$.
Keep a fixed continuation path and its circle as above, and let
$\sigma_C>1/2$ be the minimum real part on the circle. For each fixed
squarefree $k$ there is a constant $C_{C,k}$, independent of a new prime
$p\nmid k$, such that
\[
 \sum_b\sup_t(|g_{b,k}(s(t))|+|g^*_{b,k}(s(t))|)<\infty,
\]
and the subseries with $p\mid B$ satisfy respectively
\[
 \sum_{b:p\mid B}\sup_t(|g_{b,k}|+|g^*_{b,k}|)=O_k(p^{-2\sigma_C}),
 \qquad
 \sum_{b:p\mid B}\sup_t(|g_{b,kp}|+|g^*_{b,kp}|)=O_k(p^{-\sigma_C}).
\]
Consequently the prime-shift identity used below has a remainder bounded
by $C_{C,k}p^{-\sigma_C}$ uniformly over all component weights of modulus
at most one.
\end{lemma}
\begin{proof}
On the lifted path the finitely many functions $\mathfrak L_h$ are bounded;
periodicity of the individual lifted branches is not required.
The constant $C_{C,k}$ absorbs these finitely many path and circle suprema,
the corresponding bounds for $G_c$, the common factor $e^{3B_0}$,
and the finitely many $\varkappa_q$ factors with $q\mid k$.
It is independent of a new prime $p\nmid k$ and of the component index
apart from the explicit factors displayed below. The preceding
bounds give a common majorant on the circle
\[
 |g_{b,k}|+|g^*_{b,k}|\le C_{C,k}|\theta_b|
           \prod_{q^a\parallel B}6q^{-a\sigma_C}.
\]
Its sum is bounded by a constant times
\[
 \Theta\prod_{q>2}\left(1+\frac{6q^{-2\sigma_C}}{1-q^{-\sigma_C}}\right)
 <\infty.
\]
Restricting to $p\mid B$ contributes at most
$6p^{-2\sigma_C}/(1-p^{-\sigma_C})$ times the full product.
For the shifted vertex multiply by $\varkappa_p(s)$ before taking a
supremum: the factor $p^{-a\Re s}$ becomes at most
$2p^{-(a-1)\Re s}$. The resulting geometric sum is bounded by
$12p^{-\sigma_C}/(1-p^{-\sigma_C})$ times the same product.
Since $p\ge3$, the denominators are bounded away from zero.
For $p\nmid B$ use $\tau_{b,p}+v_b(p)=O(p^{-\sigma_C})$ and the first
summable majorant. The contour functional has norm at most $r^{j+1}$,
so the same estimates hold for every fixed polar moment. These estimates
justify normal summation, integration, and the subsequent prime average
without assuming uniform convergence of the component prime means.
\end{proof}

After these analytic controls, the invariant quantity is the total polar
mass. Adding a prime approximately multiplies each component by its type
at that prime, whereas the total mass remains the same at every vertex.
The following elementary spectral statement isolates exactly what that
invariance forces. It is independent of the analytic continuation needed to
put the arithmetic components into this setting.
For a bounded sequence $g=(g_p)$ on the odd primes, define, whenever
the limit exists,
\begin{equation}\label{eq:prime-mean-definition}
 \mathbb M[g]=\lim_{u\downarrow1}
 \frac{\sum_{p>2}g_p p^{-u}}{\sum_{p>2}p^{-u}}.
\end{equation}
Its normalised weights are nonnegative and escape each finite set of
primes. Thus it ignores finite changes and sends any bounded $o(1)$
sequence to zero. These are the regularity properties used in the next lemma.

\begin{lemma}[Prime averaging selects the fixed spectral value]
\label{lem:prime-spectral-selection}
Let $a(k)=(a_b(k))_b\in\ell^1$ for every squarefree $k$, with
$\sum_ba_b(k)=\Pi_0$. Suppose $|d_b(p)|\le1$, the prime mean
$\mathbb M[d_b]=\lambda_b\in[-1,1]$ exists for each $b$, and
\[
 \sum_b|a_b(kp)-d_b(p)a_b(k)|\longrightarrow0
 \quad(p\longrightarrow\infty,\ p\nmid k).
\]
Then the finite complex measure
$\sum_ba_b(k)\delta_{\lambda_b}$ on $[-1,1]$ equals $\Pi_0\delta_1$.
In particular, for finitely many spectral values the grouped coefficients
vanish except at $\lambda=1$, where their sum is $\Pi_0$.
\end{lemma}
\begin{proof}
Bounded diagonal weights can be passed through the prime average by
$\ell^1$ dominated convergence. Beginning with $\sum_ba_b(k)=\Pi_0$
and applying the shift successively shows
$\sum_b\lambda_b^ma_b(k)=\Pi_0$ for every integer $m\ge0$ and every $k$.
The remainder tends to zero also in prime mean: normalized weights
$p^{-u}/\sum_{q\nmid k}q^{-u}$ escape each finite set as $u\downarrow1$.
Thus the displayed measure and $\Pi_0\delta_1$ have the same polynomial
moments. Density of polynomials in $C([-1,1])$ proves their equality.
For a finite spectrum this last step is simply polynomial interpolation.
This is an abstract statement about the shift and its means; it supplies
no analytic continuation for a new family of arithmetic components.
\end{proof}

\begin{theorem}[Invariance principle]\label{thm:invariance}
Let $K$ be a face functional with $\Lo(K)\le1$ and corrections of $\ell^1$-rank whose components are uniformly close to base types $v^\circ_1,\dots,v^\circ_C$ with abscissa $\sigma_0$ and principal exponents in $\{-1,0,1\}$. If $\rho_0$ is a zero of $\zeta(s)$ with $\Re\rho_0>\beta'$, then, in the notation above,
\[
A^{(-1)}_j(k)=\pi_j,\qquad A^{(0)}_j(k)=A^{(1)}_j(k)=0\qquad\text{for every squarefree $k$ and every $j\ge0$.}
\]
Consequently $\zeta(s)\ne0$ for $\Re s>\beta'$ in each of the following cases:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item no class with principal exponent $-1$ contains a component;
\item every component of the classes with principal exponent $-1$ is exactly of M\"obius type, that is, $v_b(p)=-1$ for all $p\nmid B$ (so that $\eta_b=1$ by our normalisation).
\end{enumerate}
\end{theorem}

The proof never approaches $\rho_0$: the functionals $\ell_j$ read off the polar part of $F^{(k)}$ from its values on the circle, where every component is bounded, so that neither the monodromy of the powers of the $L$-functions nor the sign of the exponents $a_{cj}$ plays a role.

\begin{proof}
\emph{Step 1: an identity on the circle.} Let $g_{b,k}:=\frac12\theta_b\eta_b\gamma_BG_cr_b\,\kappa_b(k;\cdot)\,\mathfrak L_c$ for a component $b$ of the class $c$, and let $g^*_{b,k}$ be its starred analogue, so that $f_k=\sum_b(g_{b,k}+g^*_{b,k})$ near $\frac32$ by Lemma~\ref{lem:s7-Lcont}(a). All factors except $\mathfrak L_c$ are holomorphic in $\Re s>\sigma_0$, and there are finitely many classes. Hence the continuation of $f_k$ along $\gamma$ is obtained term by term, and since $F^{(k)}$ is holomorphic near $\gamma$ and equals $f_k$ near $\frac32$,
\[
F^{(k)}(s(t))=\sum_b\bigl(g_{b,k}+g^*_{b,k}\bigr)(s(t))\quad(0\le t\le2\pi),\qquad\sum_b\sup_t\bigl(|g_{b,k}(s(t))|+|g^*_{b,k}(s(t))|\bigr)<\infty ;
\]
here we use that the continuous functions $\mathfrak L_h(s(t))$ are bounded on the closed interval $[0,2\pi]$, and that the series of Lemma~\ref{lem:s7-Lcont}(a) converge uniformly on the circle. We may therefore apply $\ell_j$ term by term. Fix $j$ and put $a_b(k):=\ell_j(g_{b,k})$, $a^*_b(k):=\ell_j(g^*_{b,k})$. By \eqref{eq:n7-FP}, $\ell_j(F^{(k)})=-\ell_j(P)=\pi_j$, so that
\begin{equation}\label{eq:n7-moment}
\sum_b\bigl(a_b(k)+a^*_b(k)\bigr)=\pi_j\quad\text{for every squarefree }k,\qquad\sum_b\bigl(|a_b(k)|+|a^*_b(k)|\bigr)<\infty .
\end{equation}

\emph{Step 2: the shift law.} Let $p\nmid k$ and $\sigma_C:=\min_t\Re s(t)>\frac12$. As $\kappa_b(kp;s)=\kappa_b(k;s)\kappa_b(p;s)$, we have $g_{b,kp}=\kappa_b(p;\cdot)g_{b,k}$. If $p\nmid B$, then $\kappa_b(p;s)=\tau_{b,p}(s)=-v_b(p)+O(p^{-\sigma_C})$ on the circle by \eqref{eq:n7-bounds}; the factor depends on $s$, but its deviation from the constant $-v_b(p)$ is uniformly small, so $|a_b(kp)+v_b(p)a_b(k)|\le11p^{-\sigma_C}\sup_t|g_{b,k}|$, since $r<1$. If $p\mid B$, then $\kappa_b(p;s)=-\varkappa_p(s)$, and $|\varkappa_p\gamma_B|\le4p^{-(a_p-1)\sigma_C}\prod_{p'\mid B,\,p'\ne p}2p'^{-a_{p'}\sigma_C}$ on the circle; summing over the $B$ divisible by $p$ shows that these components contribute $O_k(p^{-\sigma_C})$ to $\sum_b|a_b(kp)|$ and $O_k(p^{-2\sigma_C})$ to $\sum_b|a_b(k)|$. With the convention $v_b(p):=0$ for $p\mid B$ we obtain, for arbitrary complex numbers $x_b,x^*_b$ of modulus at most $1$,
\begin{equation}\label{eq:n7-shift}
\sum_b\bigl(x_ba_b(kp)+x^*_ba^*_b(kp)\bigr)=-\sum_b\bigl(x_bv_b(p)a_b(k)+x^*_b\overline{v_b(p)}a^*_b(k)\bigr)+O_k\bigl(p^{-\sigma_C}\bigr).
\end{equation}

\emph{Step 3: the mean over the primes.} For a bounded sequence $(g_p)$ let
\[
\mathbb M[g]=\lim_{u\downarrow1}\ \sum_pg_p\,p^{-u}\Big/\sum_pp^{-u}
\]
if the limit exists; finitely many terms do not affect it, and $\mathbb M[g]=0$ if $\sum_pg_pp^{-u}$ is bounded for $1<u\le2$, since $\sum_pp^{-u}\to\infty$. This is so if $\sum_p|g_p|p^{-1}<\infty$; if $g_p=\chi(p)p^{iu_0}$ with a non-principal $\chi$, because $\sum_p\chi(p)p^{iu_0-u}=\log L(u-iu_0,\chi)-\ell_\chi(u-iu_0)$ and $L(1-iu_0,\chi)\ne0$; and if $g=w$ is as in \eqref{eq:s7-base}, because a Dirichlet series is continuous in its half-plane of convergence. Hence $\mathbb M[v^\circ_c]=\alpha_c$, and by \eqref{eq:s7-close}
\[
\mathbb M[v_b]=\mathbb M[\overline{v_b}]=\alpha_{c(b)}\qquad\text{for every component }b .
\]
We now apply Lemma~\ref{lem:prime-spectral-selection} to the combined
index set of components and starred components. The diagonal factors are
$-v_b(p)$ and $-\overline{v_b(p)}$, with spectral values
$\lambda_b=-\alpha_{c(b)}\in\{1,0,-1\}$.
Lemma~\ref{lem:uniform-polar-tail} supplies the required $\ell^1$ shift
error, and \eqref{eq:n7-moment} supplies the fixed total $\pi_j$ at every
vertex. Therefore
\[
 A^{(-1)}_j(k)=\pi_j,\qquad A^{(0)}_j(k)=A^{(1)}_j(k)=0.
\]
Equivalently, the first three moments form the Vandermonde system with
nodes $1,0,-1$. The spectral formulation separates this elementary
selection from the analytic continuation and uniform summability that
make it applicable. It does not permit arbitrary nonintegral principal
exponents: continuation through $s=1$ still needs the hypotheses of
Lemma~\ref{lem:s7-Lcont}(b).

\emph{Step 4: the two cases.} In case (i) we have $A^{(-1)}_j(k)=0$, so $\pi_j=0$ for all $j$, contrary to $\pi_{m-1}\ne0$. In case (ii) let $b$ be a component of a class with principal exponent $-1$. Then $\Lambda_b=\Lambda^*_b=\prod_{p\nmid B}E_p=P/\prod_{p\mid B}E_p$ and $\tau_{b,p}=1$, so by \eqref{eq:s7-R1} the half-classes with $\alpha_h=-1$ contribute to $f_k$ the function $P\,\mathcal T_k$, where
\[
\mathcal T_k(s):=\sum_Tc_T(s)\prod_{p\in T,\ p\mid k}\bigl(-\varkappa_p(s)\bigr),\qquad c_T(s):=\sum_{b:\ \rad B=T}\theta_b\,\frac{\gamma_B(s)}{\prod_{p\mid B}E_p(s)},
\]
the sums being over the finite non-empty sets $T$ of primes and over the components in question. By \eqref{eq:n7-bounds} these series converge absolutely and locally uniformly in $\Re s>\frac12$, with $\sum_T2^{|T|}|c_T(s)|<\infty$; so $\mathcal T_k$ is holomorphic there, the continuation of $\sum_{\alpha_h=-1}\mathfrak L_h\Psi_{h,k}$ along $\gamma$ is $P\mathcal T_k$, and $A^{(-1)}_j(k)=\ell_j(P\mathcal T_k)$. Hence $\ell_j(P(1+\mathcal T_k))=-\pi_j+\pi_j=0$ for all $j\ge0$. As $P(1+\mathcal T_k)$ is meromorphic near $\bar D$ with no pole other than $\rho_0$, it is holomorphic at $\rho_0$, and since $P$ has a pole there, $(1+\mathcal T_k)(\rho_0)=0$ for every squarefree $k$. Let $F$ be a finite non-empty set of primes. Then $\sum_{k\mid Q_F}\mu(k)=0$, and the sum of $\mu(k)\prod_{p\in T,\,p\mid k}(-\varkappa_p)$ over $k\mid Q_F$ is $\prod_{p\in F\cap T}(1+\varkappa_p)\prod_{p\in F\setminus T}(1-1)$; therefore
\[
0=\sum_{k\mid Q_F}\mu(k)\,(1+\mathcal T_k)(\rho_0)=\prod_{p\in F}\bigl(1+\varkappa_p(\rho_0)\bigr)\sum_{T\supseteq F}c_T(\rho_0).
\]
Since $1+\varkappa_p(s)=p^s(1+p^{-3})\ne0$, we get $\sum_{T\supseteq F}c_T(\rho_0)=0$ for every $F$, and M\"obius inversion over supersets, which converges absolutely because $\sum_T2^{|T|}|c_T(\rho_0)|<\infty$, gives $c_T(\rho_0)=0$ for all $T$. But then $\mathcal T_1(\rho_0)=\sum_Tc_T(\rho_0)=0$ and $(1+\mathcal T_1)(\rho_0)=1$, a contradiction.
\end{proof}

Landau's theorem needs a continuation along the whole real segment $(\beta',2)$; this is why the principal exponents have to be integers and why real zeros of the $L$-functions enter $\beta'$. The finiteness of the set of base types is used for uniform bounds for $\mathfrak L_h$ on the path; for a fixed finite list of twisted characters such bounds hold for a bounded set of exponents, and the number of classes may be infinite.

\begin{theorem}[Bounded sets of exponents]\label{thm:n7-lin}
Let $\frac12\le\sigma_0<1$, let $\xi_j(p):=\chi_j(p)p^{iu_j}$, $1\le j\le J$, with non-principal characters $\chi_j$ and $u_j\in\R$, and let $\mathfrak A\subset\C^J$ be a bounded set such that $v^\circ_a:=\sum_ja_j\xi_j$ satisfies $|v^\circ_a(p)|\le1$ for all primes $p$ and all $a\in\mathfrak A$. Let $\beta_0$ be the largest real zero of $\prod_jL(s-iu_j,\chi_j)$ in $(\frac12,1)$, or $\beta_0:=\frac12$ if there is none. Let $K$ be a face functional with corrections of $\ell^1$-rank such that for every component $b$ there is $a(b)\in\mathfrak A$ with $\sum_{p\nmid B}|v_b(p)-v^\circ_{a(b)}(p)|\,p^{-\sigma_0}\le B_0$, with a constant $B_0$. If $\Lo(K)\le1$, then $\zeta(s)\ne0$ for $\Re s>\max(\sigma_0,\beta_0)$.
\end{theorem}

\begin{proof}
We repeat the proof of Theorem~\ref{thm:invariance} without grouping the components into classes; let $A:=\sup_{a\in\mathfrak A}\sum_j|a_j|$ and $\beta':=\max(\sigma_0,\beta_0)$. As in the proof of Lemma~\ref{lem:s7-Lcont}(a), $\Lambda_b=\mathfrak L_{a(b)}G_{a(b)}r_b$ with $\mathfrak L_a:=\prod_jL(s-iu_j,\chi_j)^{a_j}$; the bound for $r_b$ uses only $|v^\circ_a|\le1$ and the closeness, and $g_a=\log G_a$ is bounded on compact subsets of $\Re s>\frac12$ uniformly in $a\in\mathfrak A$, because only $|v^\circ_a|\le1$ and $\sum_j|a_j|\le A$ enter. Let $\mathcal Z$ be the set of zeros in $\Re s>\frac12$ of the functions $L(s-iu_j,\chi_j)$ and $L(s+iu_j,\overline{\chi_j})$. It has no point on the real segment $(\beta',2)$, so there is a neighbourhood $U$ of this segment, of the form required in Theorem~\ref{thm:vertex-landau}, that does not meet $\mathcal Z$. On $U$, and along any path $\gamma$ as above, the logarithms of these $L$-functions, defined by continuation of their Dirichlet series, are bounded on compact sets, and $|\mathfrak L_a|\le\exp(A\max_j|\log L(s-iu_j,\chi_j)|)$ for all $a\in\mathfrak A$, whatever the signs of the exponents, and likewise for the starred products with the functions $L(s+iu_j,\overline{\chi_j})$. Hence the series of components converges locally uniformly on $U$, every $R_k$ satisfies the hypothesis of Theorem~\ref{thm:vertex-landau} with $\sigma_1=\beta'$, no pole at $s=1$ occurring, and Steps~1 and~2 of the proof of Theorem~\ref{thm:invariance} apply without change. Here $\mathbb M[v_b]=\mathbb M[v^\circ_{a(b)}]=0$ for every component. Averaging \eqref{eq:n7-shift} with $x_b=x^*_b=1$ therefore gives $\pi_j=0$ for all $j$, which is impossible at a zero of $\zeta(s)$.
\end{proof}

\subsection{Corollaries}\label{sec:s7-applications}

Theorem~\ref{thm:continuable} is Theorem~\ref{thm:invariance}(i),(ii), since $\beta'\le\max(\sigma_0,\beta(v^\circ_1),\dots,\beta(v^\circ_C))$. If the conclusion holds with $\beta'=\frac12$, it is the Riemann hypothesis, by the symmetry $\rho\mapsto1-\bar\rho$ of the zeros used in the proof of Corollary~\ref{cor:G}. Case (i) applies whenever all principal exponents lie in $\{0,1\}$, with arbitrary exponents $a_{cj}$; for instance, types uniformly close to $-\chi$, with $\chi$ real and non-principal, give $\zeta(s)\ne0$ for $\Re s>\max(\sigma_0,\beta_\chi)$ if $\Lo(K)\le1$.

\begin{corollary}[Types real up to $O(1/p)$]\label{cor:s7-quasireal}
Let $K$ be a face functional with corrections of $\ell^1$-rank, and suppose that there are real base types $v^\circ_1,\dots,v^\circ_C$ with abscissa $\sigma_0$ and principal exponents in $\{0,1\}$, a map $b\mapsto c(b)$ and constants $A,B_0$ such that $|\Im v_b(p)|\le A/p$ and $\sum_{p\nmid B}|\Re v_b(p)-v^\circ_{c(b)}(p)|\,p^{-\sigma_0}\le B_0$ for all components $b$ and all $p\nmid B$. If $\Lo(K)\le1$, then $\zeta(s)\ne0$ for $\Re s>\beta'$.
\end{corollary}

Indeed $|v_b(p)-v^\circ_{c(b)}(p)|\le|\Re v_b(p)-v^\circ_{c(b)}(p)|+Ap^{-1}$ and $\sum_pp^{-1-\sigma_0}<\infty$, so \eqref{eq:s7-close} holds and Theorem~\ref{thm:invariance}(i) applies; the non-real values $\Im v_b(p)$ are arbitrary. Since $\beta'<1$, the conclusion is a zero-free half-plane $\Re s>1-\delta$ with $\delta>0$: if $\kappa_3=Q(3)$ is attained by a face functional of this kind, the answer to Question~\ref{q:C1} is positive.

The corollary applies to corrections that can be dense in both senses. Let $\chi$ be a real non-principal character modulo $m_\chi$, let $0<c\le1$, and let $\rho$ be a function on the primes with values in $[0,1]$ such that $\rho(p)^2+c^2p^{-2}\le1$ and $|\rho(p)-\rho_\infty|\le p^{-1}$ for all $p$, with a constant $\rho_\infty\in[0,1]$; for instance $\rho(p)=(1-c^2p^{-2})^{1/2}$, with $\rho_\infty=1$. A face functional is a \emph{functional with ordered signs} if its corrections vanish outside the numbers $x^2d$ with $x$ prime, $d$ squarefree and $x\nmid d$, and
\[
Y(x^2d)=\theta_x\,\Re\bigl(\eta_x\,v_x(d)\bigr),\qquad v_x(p)=\rho(p)\chi(p)+i\,\sgn(p-x)\,\frac cp\quad(p\ne x),
\]
with $0\le\theta_x\le1$ and $|\eta_x|=1$; since $|v_x(p)|\le1$, this convenient sufficient condition gives $|Y|\le1$, and hence a face functional.

\begin{remark}\label{rem:s6-dense}
If $\rho_\infty>0$ and $\theta_x\ne0$ for infinitely many $x$, then $\sigma^*(K)=\sigma_y(K)=1$. Indeed, let $\theta_q\ne0$, and put $d_0=1$ if $\Re\eta_q\ne0$, and otherwise $\eta_q=\pm i$ and $d_0=p_2$ for a prime $p_2\ne q$. Then $\Re(\eta_q\prod_{p\mid d_0}(1+v_q(p)))$ and $\Re(\eta_qv_q(d_0))$ are non-zero, as $\Re(\pm i\,v_q(p_2))=\mp\sgn(p_2-q)\,c/p_2$. For squarefree $m$ with $q\nmid m$ the squarefree divisors of $q^2m$ contribute $0$ to $\alpha(q^2m)$, so that $\alpha(q^2m)=\theta_q\Re(\eta_q\prod_{p\mid m}(1+v_q(p)))$. For primes $p_1\equiv1\pmod{m_\chi}$ with $p_1\nmid qd_0$ we have $v_q(p_1)\to\rho_\infty$ as $p_1\to\infty$, hence $\alpha(q^2d_0p_1)\to\theta_q(1+\rho_\infty)\Re(\eta_q\prod_{p\mid d_0}(1+v_q(p)))\ne0$ and $Y(q^2d_0p_1)\to\theta_q\rho_\infty\Re(\eta_qv_q(d_0))\ne0$. As $\sum_{p_1\equiv1\,(m_\chi)}p_1^{-1}=\infty$ \cite[Ch.~4]{Dav2} and $q$ can be chosen outside any finite set of primes, the series defining $\sigma^*(K)$ and $\sigma_y(K)$ diverge for $\sigma\le1$.
\end{remark}

\begin{corollary}[Zero-free half-plane for ordered signs]\label{thm:s7-zerofree}
Let $K$ be a functional with ordered signs. If $\Lo(K)\le1$, then $\zeta(s)\ne0$ for $\Re s>\max(\frac12,\beta(\rho_\infty\chi))$, a half-plane that contains $\Re s>\beta_\chi$. In particular the Riemann hypothesis follows if $\chi$ is the non-principal character modulo $3$, or if $\rho_\infty\in\{0,1\}$.
\end{corollary}

\begin{proof}
The layers are quasi-character layers with $0\le\theta_x\le1$, so $K$ has corrections of $\ell^1$-rank. The real function $v^\circ:=\rho\chi$ is a base type with abscissa $\frac12$ and principal exponent $0$: we have $v^\circ=\rho_\infty\chi+w$ with $w:=(\rho-\rho_\infty)\chi$ and $|w(p)|\le p^{-1}$, so \eqref{eq:s7-base} holds with $J=1$ and $a_1=\rho_\infty$ if $\rho_\infty>0$, and with $J=0$ if $\rho_\infty=0$; its weighted orders are those of $\rho_\infty\chi$. Moreover $\Re v_x(p)=v^\circ(p)$ and $|\Im v_x(p)|=c/p$, and Corollary~\ref{cor:s7-quasireal} applies with $\sigma_0=\frac12$. If $\rho_\infty\in\{0,1\}$, all weighted orders are non-negative integers, and if $\chi$ is the character modulo $3$, then $L(s,\chi)=\sum_{k\ge0}\bigl((3k+1)^{-s}-(3k+2)^{-s}\bigr)>0$ for $s>0$, so that $L(s,\chi)$ has no real zeros in $(\frac12,1)$; in both cases $\beta(\rho_\infty\chi)=\frac12$.
\end{proof}

\begin{corollary}[Mixtures with M\"obius components]\label{cor:n7-mixtures}
Let $K$ be a face functional with corrections of $\ell^1$-rank whose components are either exactly of M\"obius type or uniformly close to base types with abscissa $\sigma_0$ and principal exponents in $\{0,1\}$. If $\Lo(K)\le1$, then $\zeta(s)\ne0$ for $\Re s>\beta'$, where $\beta'$ is formed with the latter base types.
\end{corollary}

This is case (ii), with the additional base type $v^\circ\equiv-1$, whose exceptional abscissa is $\frac12$. If all components are exactly of M\"obius type, $Y(Bd)=\theta_B\mu(d)$ with $|\theta_B|\le1$, as for the Liouville functional (Section~\ref{sec:liouville}), the conclusion is the Riemann hypothesis. This case is a consistency check and not a new result: here $\alpha=Y*1$ vanishes outside $1$ and the powerful numbers and is at most $\tau(B)$ in modulus at $B$, so $\sigma^*(K)\le\frac12$, and Corollary~\ref{cor:G} applies.

\subsection{Limits of the method}\label{sec:n7-limits}

\begin{remark}\label{rem:s7-boundary}
We list what Theorems~\ref{thm:invariance} and~\ref{thm:n7-lin} do not give.

(a) \emph{Components close to the M\"obius type.} A class with principal exponent $-1$ can follow the pole of $P$ at every vertex, because its mean $-\mathbb M[v_b]$ is $+1$. For exact M\"obius components the system $(1+\mathcal T_k)(\rho_0)=0$ is inconsistent; for components that are only close to $-1$, among them M\"obius-type components with a modulus, it couples the components through their deviations and may be consistent. For such corrections only the density results, Theorem~\ref{thm:G} and Proposition~\ref{prop:ydensity}, give zero-free regions.

(b) \emph{Other principal exponents.} For $\alpha\notin\{-1,0,1\}$ the point $s=1$ is a branch point of $\zeta(s)^\alpha$, and the argument, which needs a continuation along the real segment through $s=1$, does not apply; such exponents are not treated here.

(c) \emph{Real zeros and the critical line.} Real zeros of the $L$-functions at which a weighted order is not in $\{0,1,2,\dots\}$ enter $\beta'$, also when this order is a negative integer. The series over the components need not converge to the left of $\Re s=\frac12$; so the method yields at best the Riemann hypothesis.

(d) \emph{Types that are not close to finitely many base types}, beyond the bounded families of Theorem~\ref{thm:n7-lin}, for instance types involving infinitely many characters with moduli tending to infinity, and \emph{corrections that are not of $\ell^1$-rank}, which have no representation \eqref{eq:s7-R1}.

(e) \emph{Zeros of the $L$-functions.} The conclusions concern the zeros of $\zeta(s)$ only, and need no non-resonance between the $a_{cj}$; we draw no conclusion about the zeros of the $L$-functions.
\end{remark}

\subsection{Concluding remarks}\label{sec:concluding}
The argument has used admissibility only through positivity at every
squarefree contact. The additional arithmetic assumptions then determine
which continued correction series could cancel the Euler poles. The
invariance theorem is therefore a necessary-structure theorem, not a method
for constructing an admissible functional. Improving a finite Bell lower
bound does not supply the infinite contact hypotheses used here.

Theorem~\ref{thm:invariance} shows that for a large class of dense corrections $\Lo(K)\le1$ gives a zero-free half-plane $\Re s>\beta'$, and the Riemann hypothesis when $\beta'=\frac12$. For the classes listed in Remark~\ref{rem:s7-boundary}, and for face functionals in general, Question~\ref{q:C1} remains open. All conclusions about the zeros of $\zeta(s)$ are conditional on $\Lo(K)\le1$; they do not show that this hypothesis can be satisfied by any face functional, and we do not obtain an implication from the Riemann hypothesis to $\kappa_3=Q(3)$.

\section{The Liouville functional}\label{sec:liouville}

The natural candidate for a face functional with $\Lo(K)\le1$ is the functional $K^\lambda$ given by
\[
\Kh(N)=Z_3\,\lambda(N)\chi(N)\qquad(N\text{ odd}),
\]
where $\lambda$ is Liouville's function and $Z_3=\prod_{p>2}(1+p^{-3})$ as in Section~\ref{sec:s2-face}. In this section we collect what the preceding sections say about it, and we record some numerical observations.

\begin{proposition}\label{prop:liouville}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $K^\lambda$ is a face functional with vertex function $Y=\lambda$. Thus $Q(K^\lambda)=Q(3)$, and $|K^\lambda(q_n,q_n,q_n)|=1$ for every odd $n$.
\item The function $\alpha=\lambda*1$ is the indicator function of the squares, $\sigma^*(K^\lambda)=\frac12$ and $\sigma_y(K^\lambda)=1$.
\item If $\Lo(K^\lambda)\le1$, then $\kappa_3=Q(3)$ and the Riemann hypothesis holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By the second formula of \eqref{eq:s2-vertex}, the functional with vertex values $y(n)=\chi(n)\lambda(n)$ has
\[
\Kh(n)=\sum_k\frac{\mu(k)\chi(k)}{k^3}\,\chi(nk)\lambda(nk)=\chi(n)\lambda(n)\sum_k\frac{\mu(k)\lambda(k)}{k^3}=Z_3\,\chi(n)\lambda(n),
\]
since $\chi(k)^2=1$ and $\mu(k)\lambda(k)=\mu(k)^2$ for odd $k$. Hence this functional is $K^\lambda$, its vertex function is $Y=\chi y=\lambda$, and $|Y|=1$ with $Y=\mu$ on the squarefree numbers. So $K^\lambda$ is a face functional, $Q(K^\lambda)=Q(3)$ by Section~\ref{sec:s2-face}, and $|K^\lambda(q_n,q_n,q_n)|=|y(n)|=1$ for all odd $n$.

(b) The function $\lambda*1$ is multiplicative, with the value $\sum_{i=0}^b(-1)^i$ at $p^b$, that is, $1$ for even $b$ and $0$ for odd $b$. For a finite set $\mathcal P$ of odd primes, a square $m^2$ lies in $\NS_{\mathcal P}$ if and only if $m>1$ and $(m,Q_{\mathcal P})=1$; hence $\sum_{n\in\NS_{\mathcal P}}|\alpha(n)|n^{-\sigma}=\sum_{m>1,\,(m,Q_{\mathcal P})=1}m^{-2\sigma}$, which converges exactly for $\sigma>\frac12$, and $\sigma^*(K^\lambda)=\frac12$. Since $|Y|=1$ on $\NS$ and $\NS$ contains $9m$ for every squarefree $m$ prime to $3$, the series defining $\sigma_y(K^\lambda)$ diverges for $\sigma\le1$, and $\sigma_y(K^\lambda)=1$.

(c) By Theorem~\ref{thm:face}, $\Lo(K^\lambda)\le1$ gives $\kappa_3=Q(3)$. By (b), $\sigma_\flat(K^\lambda)=\frac12$, and Corollary~\ref{cor:G} gives the Riemann hypothesis.
\end{proof}

Thus every vertex of $K^\lambda$ is tight, whereas for a general face functional $|K(q_n,q_n,q_n)|=1$ is guaranteed only at the squarefree $n$. The corrections of $K^\lambda$ are $Y(Bd)=\lambda(B)\mu(d)$, so they have $\ell^1$-rank with components exactly of M\"obius type, and Theorem~\ref{thm:continuable} gives nothing beyond part~(c) (see the discussion after Corollary~\ref{cor:n7-mixtures}). We do not know whether $\Lo(K^\lambda)\le1$.

\begin{remark}[Numerical observations]\label{rem:numerical}
The following observations are numerical, they are not used anywhere in this paper, and they prove nothing; the searches are heuristic, and a violation of $\Lo(K^\lambda)\le1$ at scales or in configurations that they did not visit is not excluded.

(a) We ran best-response searches for the maximum of $|K(f,g,h)|$ over triples of step functions with values $\pm1$, with Fourier coefficients computed exactly from the jump points, starting from random step functions and from vertices with small defects. The functionals were $K^\lambda$ truncated at frequency $16383$, and the Euler truncations $K^\lambda_z$, $z=7,13,23$, with $\Kh(N)=\prod_{3\le p\le z}(1+p^{-3})\,\lambda(N)\chi(N)$ for the odd $N$ whose prime factors are at most $z$ and $\Kh(N)=0$ otherwise, truncated at frequencies between $2^{14}$ and $2^{16}$. The searches found only vertices as equilibria, and the largest values found exceeded $1$ only by truncation effects at the vertices reached, the $q_n$ with $n\le105$: for the truncated $K^\lambda$ the largest value found was $1+3.7\cdot10^{-9}$, the value of the truncated series at $q_{15}$. The truncated functionals take values of modulus $\prod_{3\le p\le z}(1+p^{-3})>1$, respectively $Z_3$, at vertices $q_n$ with $n$ above a third of the truncation frequency, which the searches did not reach; so the observations concern the explored region only. They are also weak evidence: for random control functionals on a few frequencies the same searches found their maxima at vertices as well, and for the functional with $Y=\mu$, for which $\Lo(K)>1$ by Corollary~\ref{cor:G}, they found no violation either, its violation being invisible at the scales they resolve.

(b) Near a vertex of $K^\lambda$ the loss caused by a small defect scaled with exponent $5/2$. When one of the three functions of the vertex $q_1$ was reversed on an interval of length proportional to $u$ at distance $u$ from a jump, the loss $1-K(f,g,h)$ behaved like a constant times $u^{5/2}$ for $10^{-4}\le u\le3\cdot10^{-2}$, both with the other two functions fixed and with best responses, the constant depending only on the shape of the defect. For the shift of one function by $w$, with the other two fixed, the loss is exactly $Z_3\sum_N\lambda(N)(1-\cos Nw)N^{-3}$; with best responses it is $0$, since shifting a second function by $-w$ restores the value. A formal shift of the contour in the Mellin representation of this sum, in which we do not address the convergence of the resulting sum over the zeros of $\zeta(s)$, gives no term of order $w^2$, because $L(s):=\sum_N\lambda(N)N^{-s}=(1+2^{-s})\zeta(2s)/\zeta(s)$ vanishes at $s=1$; a term $c\,w^{5/2}$ from the pole of $\zeta(2s)$ at $s=\frac12$, with $c=Z_3\,\psi(\frac12)\operatorname{Res}_{s=1/2}L(s)=0.410333\ldots$ and $\psi(s)=-\Gamma(s-3)\cos(\pi(s-3)/2)$; and terms of order $w^{3-\Re\rho}$ from the zeros $\rho$ of $\zeta(s)$. Under the Riemann hypothesis the latter are of the same order $w^{5/2}$, so that $c\,w^{5/2}$ is the leading non-oscillating term and not an asymptotic equivalent, and a zero with $\Re\rho>\frac12$ would dominate as $w\to0$. The computed loss agreed with $c\,w^{5/2}$ to within $0.2\%$ at $w=10^{-3}$, the ratio oscillating by a few tenths of a percent between $w=10^{-3}$ and $w=3\cdot10^{-2}$.
\end{remark}

\appendix
\section{Quantitative contact bounds and their limits}
\label{app:contact-quantitative}
These results sharpen the geometry of an admissible contact after the main
pole-transfer argument has been completed. They have two distinct roles.
Normalization and a density cap strengthen the Mellin lower bound; an
endpoint envelope describes what is needed to pass from a small unweighted
negative part to a small weighted one. Neither supplies admissibility of a
full-face functional. Keeping them separate from the main continuation proof
makes explicit which conclusions need no new quantitative assumption.

\subsection{Exact contacts: normalization and a density cap}
\begin{proposition}[A normalized Mellin lower bound]\label{prop:normalized-Mellin}
Put $\mathfrak b(p)=\sum_{j\ge0}(-1)^j(2j+1)^{-p}$ for $p>1$,
and $G=\mathfrak b(2)$. At an admissible squarefree face contact,
whenever the folded integral is finite and $s<2$ is real,
\begin{equation}\label{eq:normalized-Mellin-bound}
 \int_0^\pi F_k(x)K_{s-2}(x)\,dx
 >2\left(\frac2\pi\right)^{3-s}\mathfrak b(3-s).
\end{equation}
Under the hypotheses of Theorem~\ref{thm:vertex-landau}, in particular,
\begin{equation}\label{eq:strict-Abel-slope}
 \mathcal D_k'(1)=\int_0^\pi F_k(x)K_{-1}(x)\,dx
 >\frac{8G}{\pi^2}.
\end{equation}
Without that continuation hypothesis one still has the extended limit
\[
 \lim_{s\downarrow1}\frac{D_k(s)}{s-1}
 =\int_0^\pi F_k(x)K_{-1}(x)\,dx
 \in(8G/\pi^2,\infty].
\]
The derivative and limit here concern the Dirichlet variable $s$, not
an ordinary derivative of the geometric profile at $x=0$.
\end{proposition}
\begin{proof}
For $p=3-s>1$ the folded kernel has the positive Laplace representation
\[
 K_{s-2}(x)=\frac1{\Gamma(p)}
       \int_0^\infty\frac{t^{p-1}e^{-xt}}{1+e^{-\pi t}}\,dt,
 \qquad x>0.
\]
It follows by summing the geometric series; the interchange is justified
by $\sum_{m\ge0}(x+m\pi)^{-p}<\infty$.
The kernel is strictly convex. Apply Jensen's inequality to the
probability measure $F_k(x)\,dx/2$, whose mean is $\pi/2$ by
Lemma~\ref{lem:profile-mass}. This measure is not a point mass, so the
inequality is strict. At its mean the kernel equals
$(2/\pi)^p\mathfrak b(p)$, proving
\eqref{eq:normalized-Mellin-bound}. The residue of
$\Gamma(s-2)\sin(\pi(s-2)/2)$ at $s=1$ is $1$, giving
\eqref{eq:strict-Abel-slope} under absolute convergence from Landau's
argument. For the last statement, split
$K_{s-2}(x)=x^{s-3}+\sum_{m\ge1}(-1)^m(x+m\pi)^{s-3}$.
The second series is uniformly bounded and continuous for
$x\in[0,\pi]$ and $s$ in a fixed right neighbourhood of $1$.
On $(0,1)$ the first integrand increases to $F_k(x)x^{-2}$ as
$s\downarrow1$; the rest converges by domination. Thus the integral
has the asserted finite or infinite limit. Finally
$(s-1)\Gamma(s-2)\sin(\pi(s-2)/2)\to1$.
\end{proof}
These strict and quantitative signs do not construct an admissible full
face, remove the continuation assumptions, or prove the Riemann hypothesis.
The constant is the Jensen value for this normalized positive-profile
argument; it is not asserted to be the best constant for the full
arithmetically constrained class.

\begin{proposition}[A density-constrained Mellin bound]\label{prop:capped-Mellin}
Let $K$ be an admissible full-face functional and $k$ a squarefree vertex.
Put
\[
 M=\frac{\pi^2}{8}Z_3,\qquad c=\frac\pi2,\qquad
 r=\frac1M,\qquad a=c-r,\quad b=c+r.
\]
Then $0\le F_k\le M$, $0<a<b<\pi$, and for real $s<2$,
\begin{equation}\label{eq:capped-Mellin}
 \int_0^\pi F_k(x)K_{s-2}(x)\,dx
 >C_s(M):=M\int_a^b K_{s-2}(x)\,dx,
\end{equation}
with the extended interpretation when the left side is infinite.
Under the hypotheses of Theorem~\ref{thm:vertex-landau},
\begin{equation}\label{eq:capped-slope}
 \mathcal D_k'(1)>C_1(M)
 =2\sum_{j\ge0}
   \frac{(-1)^j}{\pi^2(j+1/2)^2-M^{-2}}
 >\frac{99}{100}.
\end{equation}
Without the continuation hypothesis the same lower bound holds for the
extended right limit in Proposition~\ref{prop:normalized-Mellin}.
The constant $C_s(M)$ is sharp in the relaxed class of symmetric densities
of mass two bounded by $M$, not asserted sharp in the arithmetic class.
\end{proposition}
\begin{proof}
The coefficient bound $|\Kh(m)|\le Z_3$ gives
$|F_k(x)|\le Z_3\sum_{j\ \mathrm{odd}}j^{-2}=M$.
Here $M>2/\pi$, since $Z_3\ge1$ and $\pi^3>16$.
By symmetry of $F_k$, its integral against $K_{s-2}$ equals its integral
against
\[
 J_s(x)=\tfrac12\{K_{s-2}(x)+K_{s-2}(\pi-x)\}.
\]
The positive Laplace representation shows that $J_s$ is symmetric about
$c$ and strictly increasing with $|x-c|$: its integrand is a positive
multiple of $\cosh((x-c)t)$.
This is the classical bounded-density bathtub principle
\cite[Theorem~1.14]{LiebLoss}, here proved directly for the folded kernel.
The density $F_*=M\mathbf1_{[a,b]}$ has mass two.
For every real level $q$, the pointwise inequality
$F(J_s-q)\ge-M(q-J_s)_+$ gives the dual bound
\[
 \int_0^\pi FJ_s\ge 2q-M\int_0^\pi(q-J_s)_+.
\]
Choose $q=J_s(a)=J_s(b)$. This bound is attained by $F_*$ in the relaxed
class. Equivalently, since $F_k-F_*$ has integral zero,
\[
 \int_0^\pi(F_k-F_*)J_s
 =\int_0^\pi(F_k-F_*)(J_s-q)\ge0.
\]
Both factors have the same sign inside and outside $[a,b]$.
Equality requires $F_k=F_*$ almost everywhere. This is impossible for
our continuous $F_k$, because $a,b$ are interior and $M>0$.
If the integral is infinite the assertion is immediate; otherwise all
terms in this exchange are integrable. This proves
\eqref{eq:capped-Mellin}, including sharpness for the relaxed class.
Termwise integration at $s=1$ is justified by $a>0$ and gives
\[
 M\left(\frac1{a+j\pi}-\frac1{b+j\pi}\right)
 =\frac2{\pi^2(j+1/2)^2-M^{-2}}.
\]
For an explicit rational consequence, the decreasing odd tail gives
\[
 Z_3\le\sum_{j\ \mathrm{odd}}j^{-3}
 \le\sum_{\substack{1\le j\le21\\j\ \mathrm{odd}}}j^{-3}
       +\frac1{4\cdot21^2}<\frac{263}{250},
 \qquad M<\frac{13}{10}.
\]
Increasing the permitted density cap can only decrease the minimum.
Six terms of the alternating series for $C_1(13/10)$ give a lower bound.
Use $\pi<22/7$ in the positive terms and $\pi>157/50$ in the negative
terms. The resulting rational number is larger than $99/100$ by direct
cross multiplication. The displayed derivative or extended limit is
then identified by Proposition~\ref{prop:normalized-Mellin}.
\end{proof}
The numerical value $C_1(M)=0.9981590539\ldots$ is descriptive, not the
basis of the strict rational bound. The gain over Jensen comes from a
uniform density cap; it does not assert the existence of a full-face
functional, remove the analytic continuation assumptions, or concern
an ordinary derivative of $F_k$ at zero.

\subsection{Approximate contacts: the endpoint obstruction}
The contact-slack identity of Section~\ref{sec:contact-slack} controls an
unweighted integral. A singular Mellin weight puts more importance near
zero, so mass alone cannot control it. The following sharp elementary
problem states the additional pointwise information that suffices.

\begin{lemma}[Mass and an endpoint envelope]\label{lem:weighted-slack}
Let $0\le h(x)\le Mx^\beta$ on $(0,R)$, where $M>0$, $\beta>-1$,
and $\int_0^R h\le\delta\le MR^{\beta+1}/(\beta+1)$.
If $\sigma<3$ and $\beta+\sigma>2$, then
\[
 \int_0^R h(x)x^{\sigma-3}\,dx
 \le\frac{M}{\beta+\sigma-2}
       \left(\frac{(\beta+1)\delta}{M}\right)^{
                                 (\beta+\sigma-2)/(\beta+1)}.
\]
The constant is sharp. If $\beta+\sigma\le2$, an arbitrarily small
positive mass under this envelope may have infinite weighted integral.
\end{lemma}
\begin{proof}
Set $r=((\beta+1)\delta/M)^{1/(\beta+1)}$ and
$h_*(x)=Mx^\beta\mathbf1_{(0,r)}(x)$. The function
$x^{\sigma-3}-r^{\sigma-3}$ is positive below $r$ and negative above it.
Thus $(h-h_*)(x^{\sigma-3}-r^{\sigma-3})\le0$ pointwise, and the mass
inequality proves that $h_*$ maximizes the integral. Integrate it explicitly.
It also gives the divergent example when $\beta+\sigma\le2$.
The case $\delta=0$ is immediate; sharpness for positive mass is exact in
the measurable class and approached by continuous cutoffs.
\end{proof}
The usual profile bound below is only $O(x\log(2/x))$. It does not supply
an envelope with $\beta>2-\sigma$ when $\sigma\le1$.
Thus Lemma~\ref{lem:weighted-slack} is a conditional quantitative statement,
not an assumption about all vertex profiles and not an approximate RH claim.
For $1<\sigma<2$, the known logarithmic envelope does give the explicit
split bound, for $0<\eta\le\min(R,1)$,
\[
 \int_0^R h(x)x^{\sigma-3}\,dx
 \le C\eta^{\sigma-1}
       \left(\frac{3+\log(1/\eta)}{\sigma-1}
                         +\frac1{(\sigma-1)^2}\right)
       +\delta\eta^{\sigma-3},
\]
provided $h(x)\le Cx(3+\log(1/x))$ for $x\le1$ and $\int h\le\delta$.
It follows by integrating the envelope below $\eta$ and using the mass above it.

\section{The Mellin transform and its continuation tools}\label{app:models}
This appendix gives the analytic transform argument used in the arithmetic
sections. Constructive duality is proved directly in
Section~\ref{sec:s2-duality}; no compact local-body separation is needed
for that proof. The conventions are those of Section~\ref{sec:duality}.

\subsection{A positive abscissa cannot be crossed}
\begin{lemma}[Landau's integral principle]\label{lem:positive-abscissa}
Let $f\ge0$ be locally integrable on $[1,\infty)$, and suppose
$\Psi(z)=\int_1^\infty f(u)u^{-z}\,du$ has a finite abscissa of
convergence $\sigma_c$. Then $\Psi$ cannot continue holomorphically
through the real point $\sigma_c$.
\end{lemma}
\begin{proof}
Suppose a holomorphic continuation exists on a disk of radius $r>0$
about $\sigma_c$. Set $\sigma_0=\sigma_c+r/4$. Derivatives in the
convergent half-plane satisfy
$(-1)^j\Psi^{(j)}(\sigma_0)=\int_1^\infty
f(u)u^{-\sigma_0}(\log u)^j\,du\ge0$;
logarithmic moments converge by using a slightly smaller real exponent.
The Taylor series about $\sigma_0$ converges at
$\sigma_0-r/2=\sigma_c-r/4$. Its nonnegative terms and monotone
convergence identify this finite sum with
$\int_1^\infty f(u)u^{-(\sigma_c-r/4)}\,du$, contradicting the
abscissa. This is the classical integral version of Landau's argument
\cite[Lemma~15.1]{MV}.
\end{proof}

\subsection{The Mellin transform of a profile}\label{sec:apA-mellin}

\begin{proof}[Proof of Lemma~\ref{lem:positivity}\textup{(a)}]
We begin with the bound. Let $\Sigma(x)=\sum_j|\sin(jx)|\,j^{-2}$. Since $|B(n)|=|\Kh(n)|$, we have $|F_k(x)|\le|Y(k)|\,\|\Kh\|_\infty\Sigma(x)$, and $\Sigma(x)\le\sum_jj^{-2}=\pi^2/8$. For $0<x\le1$ the inequality $|\sin(jx)|\le\min(jx,1)$, together with $\sum_{j\le1/x}j^{-1}\le1+\log(1/x)$ and $\sum_{j>1/x}j^{-2}\le2x$, gives $\Sigma(x)\le x(3+\log(1/x))$; for $x>1$, $\pi^2/8<3x$. This proves the bound.

Next we evaluate the sine integral $I(w)=\int_0^\infty v^{w-1}\sin v\,dv$, which, since $|\sin v|\le\min(v,1)$, converges absolutely for $-1<\Re w<0$. For $0<\Re u<1$, Cauchy's theorem applied to $z^{u-1}e^{\pm iz}$ on the boundary of $\{r<|z|<R,\ 0<\pm\arg z<\pi/2\}$ gives $\int_0^\infty v^{u-1}e^{\pm iv}\,dv=e^{\pm i\pi u/2}\Gamma(u)$: the integral over the small arc is $O(r^{\Re u})$, and that over the large arc is $O(R^{\Re u-1})$ by Jordan's inequality $\sin\theta\ge2\theta/\pi$. Hence $\int_0^\infty v^{u-1}\cos v\,dv=\Gamma(u)\cos(\pi u/2)$. For $-1<\Re w<0$ we integrate by parts, the boundary terms $w^{-1}v^w\sin v$ vanishing at $0$ and $\infty$, and apply this with $u=w+1$:
\[
I(w)=-\frac1w\int_0^\infty v^w\cos v\,dv=-\frac{\Gamma(w+1)}{w}\cos\frac{\pi(w+1)}{2}=\Gamma(w)\sin\frac{\pi w}{2}.
\]
The substitution $v=jx$ gives $\int_0^\infty\sin(jx)\,x^{w-1}\,dx=j^{-w}I(w)$.

We now integrate termwise. By the bound, the partial sums of the series for $F_k$ are dominated by $|Y(k)|\,\|\Kh\|_\infty\Sigma(x)$, and $\Sigma(x)x^{\Re w-1}$ is integrable on $(0,\infty)$: it is $O(x^{\Re w}(1+\log(1/x)))$ near $0$, where $\Re w>-1$, and $O(x^{\Re w-1})$ near $\infty$, where $\Re w<0$. By dominated convergence
\[
\int_0^\infty F_k(x)\,x^{w-1}\,dx=Y(k)\sum_j\frac{B(kj)}{j^2}\,j^{-w}I(w)=I(w)\,D_k(2+w),
\]
the integral converging absolutely. The left-hand side of \eqref{eq:s2-mellin} is holomorphic in $-1<\Re w<0$, since $\Gamma$ has no poles there and $D_k(2+w)$ is holomorphic for $\Re w>-1$; hence so are the integrals.

To fold the integral onto $(0,\pi)$, we split $(0,\infty)$ into the intervals $(m\pi,(m+1)\pi)$ and use $F_k(x+m\pi)=(-1)^mF_k(x)$:
\[
\int_0^\infty F_k(x)\,x^{w-1}\,dx=\sum_{m\ge0}(-1)^m\int_0^\pi F_k(x)(x+m\pi)^{w-1}\,dx=\int_0^\pi F_k(x)K_w(x)\,dx .
\]
The interchange of summation and integration is justified by $\sum_m\int_0^\pi|F_k(x)|\,|(x+m\pi)^{w-1}|\,dx=\int_0^\infty|F_k(x)|\,x^{\Re w-1}\,dx<\infty$, which also gives the absolute convergence of the last integral. This proves \eqref{eq:s2-mellin}.

It remains to prove the positivity statements. Let $-1<w<0$. Then $\Gamma(w)=\Gamma(w+1)/w<0$ and $\sin(\pi w/2)<0$, so $\Gamma(w)\sin(\pi w/2)>0$. For $x>0$ the terms $(x+m\pi)^{w-1}$ decrease strictly to $0$ as $m$ increases, so the alternating series $K_w(x)$ has sum at least $x^{w-1}-(x+\pi)^{w-1}>0$.
\end{proof}

\begin{remark}[Folding under absolute convergence]\label{rem:apA-folding}
The folding step uses only the relation $F_k(x+m\pi)=(-1)^mF_k(x)$ and absolute convergence. Let $w<0$ be real, let $k$ be odd, and suppose that $\int_0^\infty|F_k(x)|\,x^{w-1}\,dx<\infty$. For $x>0$ the terms $(x+m\pi)^{w-1}$ decrease strictly to $0$, so the series $K_w(x):=\sum_{m\ge0}(-1)^m(x+m\pi)^{w-1}$ converges, its partial sums lie between $0$ and $x^{w-1}$, and $K_w(x)\ge x^{w-1}-(x+\pi)^{w-1}>0$; splitting $(0,\infty)$ as above and using dominated convergence with the majorant $|F_k(x)|x^{w-1}$ on $(0,\pi)$, we obtain $\int_0^\infty F_k(x)\,x^{w-1}\,dx=\int_0^\pi F_k(x)K_w(x)\,dx$.
\end{remark}

\section{Local factors and the localisation identity}\label{app:local}

In this appendix we prove Proposition~\ref{prop:localisation}. We use the notation of Section~\ref{sec:G}: $K$ is a face functional with vertex function $Y=\mu*\alpha$, so that $\alpha(1)=1$, $\alpha(n)=0$ for squarefree $n>1$ and $|\alpha(n)|\le\tau(n)$, and $E_q$, $\vartheta_q$, $\ell_q$, $P$, $W_S$ are as defined there. The first step expresses the vertex series at a squarefree vertex through $\alpha$, as a sum of Euler products with explicit local factors.

For an odd prime $q$, $a\in\{0,1\}$ and an integer $b\ge0$ put
\[
L_q(a,b;s)=\sum_{\substack{c\ge0\\ a+c-b\in\{0,1\}}}(-1)^{a+c-b}\,\vartheta_q(s)^{[c\ge1]}\,q^{-cs},
\]
where $[c\ge1]$ is $1$ if $c\ge1$ and $0$ if $c=0$.

\begin{lemma}[Vertex formula]\label{lem:apB-vertex}
Let $k$ be squarefree and $\sigma>1$. Then
\[
\sum_jB(kj)\,j^{-s}=\sum_e\alpha(e)\prod_qL_q\bigl(\ord_q(k),\ord_q(e);s\bigr),
\]
where the product is over all odd primes and converges absolutely, and the series over $e$ converges absolutely. Moreover $L_q(a,b;s)$ equals $E_q(s)$ for $(a,b)\in\{(0,0),(1,1)\}$, $-1$ for $(a,b)=(1,0)$, $q^{-bs}\vartheta_q(s)(1-q^{-s})$ for $a=0$, $b\ge1$, and $q^{-(b-1)s}\vartheta_q(s)(1-q^{-s})$ for $a=1$, $b\ge2$. In particular $L_q(1,b;s)=q^{s}L_q(0,b;s)$ for $b\ge2$, and $\vartheta_q(s)(1-q^{-s})=\ell_q(s)E_q(s)$.
\end{lemma}

\begin{proof}
Since $k$ is squarefree, $Y(k)=\mu(k)=\pm1$, and \eqref{eq:Dk} gives $\sum_jB(kj)j^{-s}=Y(k)D_k(s)=\sum_MY(kM)\vartheta_s(M)M^{-s}$. We substitute $Y(kM)=\sum_{e\mid kM}\alpha(e)\mu(kM/e)$ and collect the terms with the same $e$:
\[
\sum_jB(kj)\,j^{-s}=\sum_e\alpha(e)\,I_k(e),\qquad I_k(e)=\sum_{M:\ e\mid kM}\mu(kM/e)\,\vartheta_s(M)\,M^{-s}.
\]
The rearrangement is legitimate. Indeed, $|1-p^{s-3}|\le2\max(1,p^{\sigma-3})$ gives $|\vartheta_s(M)|M^{-\sigma}\le2^{\omega(M)}M^{-\min(\sigma,3)}$, and $\sum_{e\mid kM}|\alpha(e)|\le\sum_{e\mid kM}\tau(e)\le\tau(kM)^2\le\tau(k)^2\tau(M)^2$; hence the double series is dominated by $\tau(k)^2\sum_M\tau(M)^2\,2^{\omega(M)}M^{-\min(\sigma,3)}<\infty$. This also shows that $\sum_e|\alpha(e)|\,|I_k(e)|<\infty$.

The condition that $e\mid kM$ with $kM/e$ squarefree, the sign $\mu(kM/e)$, and the factors $\vartheta_s(M)=\prod_{q\mid M}\vartheta_q(s)$ and $M^{-s}$ are products of local conditions and factors. With $a=\ord_q(k)$, $b=\ord_q(e)$ and $c=\ord_q(M)$, the prime $q$ imposes $a+c-b\in\{0,1\}$ and contributes the factor $(-1)^{a+c-b}\vartheta_q(s)^{[c\ge1]}q^{-cs}$. If $q\nmid ke$, then only $c\in\{0,1\}$ is admissible, with the factors $1$ and $q^{-3}-q^{-s}=O(q^{-\sigma})$. Hence the sum over $M$ is an absolutely convergent Euler product, $I_k(e)=\prod_qL_q(\ord_q(k),\ord_q(e);s)$. The admissible values of $c$ and the local sums are as follows:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$(a,b)$ & admissible $c$ & $L_q(a,b;s)$\\
\midrule
$(0,0)$ and $(1,1)$ & $0,\ 1$ & $1-q^{-s}\vartheta_q(s)$\\
$(1,0)$ & $0$ & $-1$\\
$(0,b)$, $b\ge1$ & $b,\ b+1$ & $\vartheta_q(s)\bigl(q^{-bs}-q^{-(b+1)s}\bigr)$\\
$(1,b)$, $b\ge2$ & $b-1,\ b$ & $\vartheta_q(s)\bigl(q^{-(b-1)s}-q^{-bs}\bigr)$\\
\bottomrule
\end{tabular}
\end{center}
Since $1-q^{-s}\vartheta_q=E_q$, this is the stated list, and the last two rows give $L_q(1,b;s)=q^{s}L_q(0,b;s)$ for $b\ge2$. The identity $\vartheta_q(1-q^{-s})=\ell_qE_q$ is the definition of $\ell_q$, which proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:localisation}]
Every $g\mid Q_S$ is squarefree, so $D_g(s)=\mu(g)\sum_jB(gj)j^{-s}$, and Lemma~\ref{lem:apB-vertex} gives, the sum over $g$ being finite,
\[
\sum_{g\mid Q_S}g^{-s}D_g(s)=\sum_e\alpha(e)\,J_S(e),\qquad J_S(e)=\sum_{g\mid Q_S}\mu(g)\,g^{-s}\prod_qL_q\bigl(\ord_q(g),\ord_q(e);s\bigr),
\]
with $\sum_e|\alpha(e)J_S(e)|\le\sum_{g\mid Q_S}g^{-\sigma}\sum_e|\alpha(e)|\,|I_g(e)|<\infty$. Write $b_q=\ord_q(e)$. The divisors $g$ of $Q_S$ correspond to the subsets $T\subseteq S$, with $\ord_q(g)=1$ exactly for $q\in T$ and $\mu(g)g^{-s}=\prod_{q\in T}(-q^{-s})$; hence the sum over $T$ factorises:
\[
J_S(e)=\prod_{q\notin S}L_q(0,b_q;s)\prod_{q\in S}\bigl(L_q(0,b_q;s)-q^{-s}L_q(1,b_q;s)\bigr).
\]
By Lemma~\ref{lem:apB-vertex} and $E_q=1-q^{-s}\vartheta_q$, the factor at $q\in S$ is
\[
L_q(0,b;s)-q^{-s}L_q(1,b;s)=\begin{cases}
E_q+q^{-s}=1+q^{-3}, & b=0,\\
q^{-s}\bigl(\vartheta_q(1-q^{-s})-E_q\bigr)=q^{-s}(\vartheta_q-1)=-q^{-3}, & b=1,\\
0, & b\ge2,
\end{cases}
\]
the last case because $L_q(1,b;s)=q^{s}L_q(0,b;s)$ for $b\ge2$. Consequently $J_S(e)=0$ if $q^2\mid e$ for some $q\in S$. Otherwise write $e=e_Se'$ as in Proposition~\ref{prop:localisation}. For $q\notin S$ we have $L_q(0,0;s)=E_q(s)$ and $L_q(0,b;s)=q^{-bs}\ell_q(s)E_q(s)$ for $b\ge1$, and $\prod_{q\notin S}E_q(s)\prod_{q\in S}(1+q^{-3})=P(s)W_S(s)$. Therefore
\[
J_S(e)=P(s)W_S(s)\,{e'}^{-s}\prod_{q\mid e'}\ell_q(s)\prod_{q\mid e_S}\frac{-q^{-3}}{1+q^{-3}}
=P(s)W_S(s)\,\frac{\mu(e_S)}{\prod_{q\mid e_S}(q^3+1)}\,{e'}^{-s}\prod_{q\mid e'}\ell_q(s).
\]
Since $\alpha(1)=1$ and $\alpha(e)=0$ for squarefree $e>1$, only $e=1$, with $J_S(1)=P(s)W_S(s)$, and the $e\in\NS_S$, with $\alpha(e)J_S(e)=P(s)W_S(s)\,b_e(S;s)$, contribute. This gives the identity $\sum_{g\mid Q_S}g^{-s}D_g(s)=P(s)W_S(s)R_S(s)$. Finally, $P(s)W_S(s)\ne0$ for $\sigma>1$, because $P$ is an absolutely convergent product of non-zero factors; so the absolute convergence of $\sum_e\alpha(e)J_S(e)$ gives that of $R_S(s)$. This proves the proposition.
\end{proof}

\section*{Verification and review status}
The AI assistance disclosed on the first page is not independent external
peer review. The author remains responsible for the statements, proofs,
and approval of any submitted version.

\end{document}